\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[hmargin=23mm,vmargin=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathptmx,microtype}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Shaving Solitaire: From a Clock to Bulgarian Solitaire},
 pdfauthor={Muhamad Wakid},pdfsubject={Integer partitions and finite dynamical systems},
 pdfkeywords={Bulgarian solitaire, integer partitions, finite dynamical systems, Garden of Eden partitions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\core}{core}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Fib}{Fib}
\newcommand{\Bcal}{\mathcal{B}}
\newcommand{\Em}{E_{\max}}
\newcommand{\hd}{\widehat{\tau}_d}
\newcommand{\ind}{\mathbf{1}}
\setlist[enumerate]{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 2pt}

\begin{center}
 {\LARGE Shaving Solitaire: From a Clock to Bulgarian Solitaire\par}
 \vspace{12pt}
 {\large Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}\par}
\end{center}

\begin{abstract}
In $d$-shaving solitaire each pile within $d$ cards of the largest
contributes one card to a new pile. For $d=0$ the pile count determines
the first visit to the all-singleton partition. Under this rule the number
of partitions of $n$ without a predecessor is asymptotic to
$\pi p(n)/\sqrt{6n}$, where $p(n)$ counts partitions. For fixed $d$,
deleting singletons gives a finite return
map whose periodic orbits determine all cycle lengths for $n\ge n_1(d)$.
These lengths are affine in $n$. We prove that
$n_1(d)=E_{\max}(d)+2d+O(\sqrt d)$, where $E_{\max}(d)$ is the largest
number of cells outside the first row and column of a recurrent partition.
For fixed $n$ we compute the least cutoff from which all cycles agree
with Bulgarian solitaire and bound it by $(2+o(1))n/\log_2 n$.
For each fixed $d\ge1$ the maximum entry time is eventually affine up
to a periodic correction, which is constant for $1\le d\le13$.
\end{abstract}


\section{Introduction}\label{sec:intro}

In Bulgarian solitaire, a move takes one card from every pile and forms a new
pile from the removed cards. Drawing the piles as rows of a Ferrers diagram,
one can view the move as turning the first column into a row. We study the
effect of selecting a column by its distance from the right edge of the diagram.

\begin{definition}[$d$-shaving solitaire]\label{def:game}
Fix an integer $d\ge0$. If the largest pile has size $L$, remove one card
from every pile of size at least $L-d$. Form a new pile from the removed
cards, discard empty piles and sort all piles in weakly decreasing order.
Denote the resulting map by $\tau_d$.
\end{definition}

Equivalently, move column $\max\{1,L-d\}$ to a row and close the gaps in
the diagram. At $d=0$ this is the last column, so only the largest piles
lose a card. We call this rule \emph{top shaving}. For $d\ge n-1$ the
move on every partition of $n$ is the Bulgarian move. The selected column
can change from one step to the next. For example, at $d=1$ we have
\[
 (5,4,2,1)\longmapsto(4,3,2,2,1)\longmapsto(3,2,2,2,2,1).
\]
The first move selects column four and the second selects column three.

\paragraph{Related work.}
Brandt~\cite{Brandt} characterized and counted the cycles of Bulgarian
solitaire. In particular, for $n=k(k+1)/2$ the staircase $(k,k-1,\ldots,1)$
is the unique recurrent partition. Igusa~\cite{Igusa} and
Etienne~\cite{Etienne} established the sharp bound $k^2-k$ on the number
of moves needed to reach it. Griggs and Ho~\cite{GH} gave another proof
and bounded the time to reach a cycle by $k^2-2k-1$ for
$k(k-1)/2<n<k(k+1)/2$ and $k\ge4$.
Gardner~\cite{Gardner} popularized the game in 1983. Hopkins~\cite{Hopkins12}
and Drensky~\cite{Drensky} survey its history and variants.

Hopkins and Jones~\cite{HJ} studied the first-column operation on partitions
and a related shift on compositions. Hopkins~\cite{Hopkins09} considered
moving the first $k$ columns to rows. Other variants determine how many cards
a pile loses from its size~\cite{Olson}, prescribe layers counted from the
bottom~\cite{EJS}, or take up to a fixed number of cards from each
pile~\cite{Hopkins24}. Austrian solitaire collects cards in a bank before
forming new piles~\cite{Akin,Silva}. In Montreal solitaire the order of
the piles and the gaps between them matter~\cite{Cannings,Drensky}.
Our rule acts on unordered partitions and compares each pile with the
current maximum. We have found no instance of this particular moving
cutoff in the works cited here.

\paragraph{Main results.}
In top shaving each move increases the pile count by one until all
$n$ cards are singletons. The $n$ hooks form the unique cycle.
For $n\ge4$ only $(n-2,2)$ takes $n-3$ moves to enter it
(Theorems~\ref{thm:clock} and~\ref{thm:entry}).
Counting predecessors gives a generating function and a two-term
estimate for the number of partitions without a predecessor
(Propositions~\ref{prop:pred} and~\ref{prop:gf}, Theorem~\ref{thm:garden}).

For general $d$, every cycle visits a \emph{short} partition, one with
largest part at most $d+1$. Deleting the singletons at each such visit
leaves a \emph{core}. For $n\ge n_1(d)$ the first return on recurrent
cores is governed by a finite map $F_d$ independent of $n$.
Each periodic orbit $(C_1,\ldots,C_p)$ gives one cycle of length
$pn-\sum_{j=1}^p|C_j|$ (Theorem~\ref{thm:main}). In particular, the
number of cycles stabilizes.

To locate the least such threshold $n_1(d)$, we study the \emph{excess}, the number of cells
outside the first row and column. Let $\Em(d)$ be its maximum on
recurrent partitions over all deck sizes and put $T_j=j(j+1)/2$.
Tracking the ages of interior rows and the losses of excess gives, for
$d\ge1$ (Theorems~\ref{thm:excess}, \ref{thm:threshold} and~\ref{th:link}),
\[
 T_{d-1}\le\Em(d)\le T_d-\lceil d/6\rceil,\qquad
 T_{d+1}\le n_1(d)\le T_{d+1}+2d-1-\lceil d/6\rceil .
\]
We determine the exact maximum on constant-excess cycles and prove
$n_1(d)=\Em(d)+2d+O(\sqrt d)$. The difference $n_1(d)-T_{d+1}$ has
linear order along multiples of two, three or five.

For fixed $n$, recording exits from runs of tall states gives the least
cutoff $D(n)$ from which the Bulgarian cycles persist without additional
cycles (Theorems~\ref{th:cut} and~\ref{th:log}). Section~\ref{sec:computation}
uses diagonal hooks to count core orbits, exhibits a binary rotation
giving at least $52{,}488$ orbits at $d=226$, and determines the
eventual slope of the maximum entry time from a finite set of starting
cores.

\section{Notation and the two kinds of moves}\label{sec:moves}

For $n\ge1$, write $\mathcal P(n)$ for the set of partitions
$\lambda=(\lambda_1,\ldots,\lambda_\ell)$ of $n$ in weakly decreasing
order. We use $|\lambda|=n$ for the sum of the parts, $\ell(\lambda)=\ell$
for their number, and $a^k$ for $k$ copies of $a$. A union of partitions
is a multiset union followed by sorting. Write
\[
 c(\lambda)=\#\{i:\lambda_i\ge2\},\qquad
 u(\lambda)=\#\{i:\lambda_i=1\}=\ell(\lambda)-c(\lambda).
\]
The \emph{excess} is
\begin{equation}\label{eq:excess}
 E(\lambda)=\sum_{i=2}^\ell(\lambda_i-1)=n-\lambda_1-\ell(\lambda)+1.
\end{equation}
It vanishes exactly on the hooks $(h,1^{n-h})$, $1\le h\le n$.

Put $L=\lambda_1$, $I_d(\lambda)=\{i:\lambda_i\ge L-d\}$ and
$m=|I_d(\lambda)|$. The parts of $\tau_d(\lambda)$ are the positive
values among $\lambda_i-\ind_{\{i\in I_d(\lambda)\}}$, together with $m$.
Let $\beta$ denote the Bulgarian move. We call $\lambda$ \emph{short} if
$L\le d+1$ and \emph{tall} otherwise. We suppress $n$ in the notation
$S_d=\{\lambda\in\mathcal P(n):\lambda_1\le d+1\}$.
A partition is \emph{recurrent} if $\tau_d^k(\lambda)=\lambda$ for some
$k\ge1$. Each recurrent orbit is a cycle, and every orbit eventually reaches
a cycle because $\mathcal P(n)$ is finite.

\begin{lemma}[Tall moves]\label{lem:tall}
If $L\ge d+2$ and $\mu=\tau_d(\lambda)$, all singletons survive and
\begin{equation}\label{eq:tall}
 \ell(\mu)=\ell(\lambda)+1,\qquad
 \mu_1=\max\{L-1,m\},\qquad
 E(\mu)-E(\lambda)=-\max\{0,m-L+1\}.
\end{equation}
In particular the excess cannot increase, and equality forces
$\mu_1=L-1$.
\end{lemma}

\begin{proof}
The cutoff is at least two. Every shaved pile survives, so precisely one
pile is added. A largest pile leaves $L-1$ cards, and every unshaved pile
has at most $L-d-1\le L-1$ cards. The new pile has size $m$. Substitution
in \eqref{eq:excess} gives $E(\mu)-E(\lambda)=L-\mu_1-1$.
\end{proof}

\begin{lemma}[Short moves]\label{lem:short}
If $\lambda\in S_d$, then $\tau_d(\lambda)=\beta(\lambda)$ and
\begin{equation}\label{eq:short}
 \ell(\beta(\lambda))=c(\lambda)+1,\qquad
 E(\beta(\lambda))-E(\lambda)=\min\{\ell(\lambda),L-1\}-c(\lambda).
\end{equation}
\end{lemma}

\begin{proof}
Since $L-d\le1$, every pile is shaved. Exactly $c(\lambda)$ old piles
survive, and the new pile has size $\ell(\lambda)$. The largest part is
$\max\{L-1,\ell(\lambda)\}$. The result follows from \eqref{eq:excess}.
\end{proof}

\begin{corollary}[Return to a short state]\label{cor:short}
From any tall $\lambda$ a short state is reached in at most
$n-d-\ell(\lambda)$ moves. In particular, every cycle meets $S_d$.
\end{corollary}

\begin{proof}
A tall partition has at most $n-d-1$ parts. Each move from a tall state
increases the number of parts by one, so the orbit must have reached a
short state by the time the length would be $n-d$.
\end{proof}

For $\sigma\in S_d$ define the first positive return time and the first
return map by
\begin{equation}\label{eq:return}
 t_d(\sigma)=\min\{t\ge1:\tau_d^t(\sigma)\in S_d\},\qquad
 R_d(\sigma)=\tau_d^{t_d(\sigma)}(\sigma).
\end{equation}
The return time is one when $\beta(\sigma)$ is short.

\begin{lemma}[Number of nonsingletons at a return]\label{lem:count}
If $\sigma\in S_d$ has a predecessor, then $c(\sigma)\le d+2$.
If the predecessor is tall, its largest part is $d+2$ and it has at most
$d+1$ nonsingletons.
\end{lemma}

\begin{proof}
For a short predecessor $y$, the new pile has size $\ell(y)$.
It belongs to $\sigma\in S_d$, so $\ell(y)\le d+1$.
At most $\ell(y)$ old piles survive. For a tall predecessor $y$, the
inequalities $d+2\le y_1\le\sigma_1+1\le d+2$ force $y_1=d+2$.
The cutoff is then two, so the new pile has size $c(y)\le d+1$ and all
old singletons stay singletons. In either case at most $d+1$ old piles
and one new pile can contribute to $c(\sigma)$.
\end{proof}

\section{Top shaving}\label{sec:top}

Throughout this section $d=0$, $\tau=\tau_0$ and $S_0=\{(1^n)\}$.
Each move takes one card from every pile of maximum size. We first
determine the recurrent states and the time needed to reach them, then
count the partitions with no predecessor.

\subsection{The clock and entry into the cycle}

\begin{theorem}[The clock]\label{thm:clock}
Let $n\ge1$ and $\lambda\in\mathcal P(n)$.
\begin{enumerate}
\item[(a)] If $\lambda\ne(1^n)$ then $\ell(\tau(\lambda))=\ell(\lambda)+1$,
and $\tau((1^n))=(n)$.
\item[(b)] The first visit to $(1^n)$ occurs at time $n-\ell(\lambda)$,
where the initial state has time zero.
\item[(c)] The $n$ hooks form the unique cycle. In cyclic order they are
$(h,1^{n-h})$ for $h=n,n-1,\ldots,1$.
\item[(d)] Writing $k=\ell(\lambda)$, we have
\begin{equation}\label{eq:clock-fibres}
 \tau^{n-1}(\lambda)=
 \begin{cases}
 (1^n),& k=1,\\
 (n-k+2,1^{k-2}),&2\le k\le n.
 \end{cases}
\end{equation}
In particular, $\tau^{n-1}(\lambda)=\tau^{n-1}(\mu)$ if and only if
$\ell(\lambda)=\ell(\mu)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Every partition other than $(1^n)$ is tall, so Lemma~\ref{lem:tall}
gives the increase in length. At $(1^n)$ all piles disappear and the
new pile has size $n$. Since $(1^n)$ is the only partition of length
$n$, this proves (a) and (b).

A hook with largest part $h\ge2$ has a unique largest pile. Its image
is $(h-1,1^{n-h+1})$. Thus
\[
 \tau^j((1^n))=(n-j+1,1^{j-1})\qquad(1\le j\le n).
\]
These hooks are distinct, and every orbit visits $(1^n)$ by (b).
This proves (c). At time $n-1$ exactly $k-1$ moves have elapsed since
the first visit to $(1^n)$, which gives \eqref{eq:clock-fibres}.
The $n$ possible values of $k$ give distinct hooks.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=2.65cm,y=1.02cm,font=\small,
  pile/.style={draw=black!65,rounded corners=2pt,minimum width=17mm,
    minimum height=6.5mm,inner sep=1.5pt},
  hook/.style={pile,draw=blue!62!black,line width=.85pt,fill=blue!7},
  move/.style={-{Stealth[length=4.7pt,width=4.2pt]},draw=black!70,
    line width=.52pt,shorten >=1pt,shorten <=1pt},
  hookarrow/.style={move,draw=blue!62!black,line width=.85pt}]
\node[hook] (h1) at (0,0) {$(6)$};
\node[hook] (h2) at (1,0) {$(5,1)$};
\node[hook] (h3) at (2,0) {$(4,1^2)$};
\node[hook] (h4) at (3,0) {$(3,1^3)$};
\node[hook] (h5) at (4,0) {$(2,1^4)$};
\node[hook] (h6) at (5,0) {$(1^6)$};
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6}
  \draw[hookarrow] (h\i) -- (h\j);
\draw[hookarrow] (h6.north) .. controls (4.1,1.17) and (.9,1.17) .. (h1.north);
\node[pile] (a) at (1,-1) {$(3,3)$};
\node[pile] (b) at (2,-1) {$(2^3)$};
\node[pile] (c) at (1,-2) {$(4,2)$};
\node[pile] (e) at (2,-2) {$(3,2,1)$};
\node[pile] (f) at (3,-1) {$(2^2,1^2)$};
\draw[move] (a) -- (b);
\draw[move] (b) -- (h4);
\draw[move] (c) -- (e);
\draw[move] (e) -- (f);
\draw[move] (f) -- (h5);
\foreach \i/\j in {1/0,2/1,3/2,4/3,5/4,6/5}
  \node[font=\footnotesize] at (\j,-2.63) {$\ell=\i$};
\end{tikzpicture}
\caption{Top shaving on the eleven partitions of $6$. The six hooks
in the top row form the cycle. Each arrow advances one column except
the return from $(1^6)$ to $(6)$. The last states before entry from
outside the cycle are $(2^3)$ and $(2^2,1^2)$.}
\label{fig:top}
\end{figure}

The first visit to a hook can precede the first visit to $(1^n)$,
as Figure~\ref{fig:top} illustrates. Define
$T(\lambda)=\min\{t\ge0:\tau^t(\lambda)\text{ is a hook}\}$.

\begin{theorem}[Entry into the cycle]\label{thm:entry}
Let $\lambda\in\mathcal P(n)$.
\begin{enumerate}
\item[(a)] A non-hook $\lambda$ maps to a hook exactly when
$\lambda=(2^h,1^{n-2h})$ for an integer $2\le h\le n/2$.
Its image is then $(h,1^{n-h})$.
\item[(b)] If $\lambda$ is a non-hook and
$\tau^{T(\lambda)}(\lambda)=(h,1^{n-h})$, then $h\ge2$ and
\begin{equation}\label{eq:entry}
 T(\lambda)=n+1-\ell(\lambda)-h.
\end{equation}
\item[(c)] For $n\ge4$ the maximum of $T$ is $n-3$, attained only
at $(n-2,2)$. For $n\le3$ every partition is a hook.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $L$ be the largest part of a non-hook, with multiplicity $m$.
If $L\ge3$, all $m$ shortened piles still have size at least two.
A hook image would force $m=1$ and all remaining original parts
to be ones, contrary to the hypothesis. Hence a hook image requires
$L=2$, in which case $m\ge2$ and the image is $(m,1^{n-m})$.
This proves (a) and shows that $h\ge2$ in (b).
The length increases by one at each move up to entry, so that
$\ell(\lambda)+T(\lambda)=n-h+1$. This gives \eqref{eq:entry}.

Every non-hook has at least two parts. Thus $T(\lambda)\le n-3$,
with equality only when $\ell(\lambda)=h=2$. To characterize equality,
take $\lambda=(a,b)$ with $a\ge b\ge2$ and set $r=a-b$. The first
$r$ moves give $(a-j,b,1^j)$ at time $j$ for $0\le j\le r$. Next,
\[
 \tau^i((b,b,1^r))=(b-i,b-i,2^i,1^r)\qquad (0\le i\le b-2).
\]
Indeed, while $b-i\ge3$, exactly two piles are largest and they
produce a new pile of size two. At $i=b-2$ we have $(2^b,1^r)$,
which maps to $(b,1^{n-b})$. All earlier states are non-hooks.
Consequently $T((a,b))=a-1$, and this equals $n-3$ precisely for
$b=2$. A non-hook needs at least four cards, proving the last claim.
\end{proof}

\subsection{Predecessors and Garden of Eden partitions}

For a part value $v$ of $\mu$, write $\mu\setminus v$ for the
partition obtained by deleting one copy of $v$. Call $v$
\emph{admissible} if $\mu\setminus v$ is nonempty and its largest
part occurs at least $v$ times. Let $A(\mu)$ be the set of
admissible values, counting each value only once.

\begin{proposition}[Predecessors]\label{prop:pred}
For $\mu\in\mathcal P(n)$,
\begin{equation}\label{eq:pred}
 \#\{\lambda\in\mathcal P(n):\tau(\lambda)=\mu\}
 =|A(\mu)|+\mathbf{1}_{\{\mu=(n)\}}.
\end{equation}
\end{proposition}

\begin{proof}
The indicator accounts for the predecessor $(1^n)$. For any other
predecessor, the largest part $L\ge2$ occurs some $m$ times. Removing
the new pile $m$ from the image leaves a partition with largest part
$L-1$ of multiplicity at least $m$. Hence $m$ is admissible.

Conversely, let $v$ be admissible and let $M$ be the largest part of
$\mu\setminus v$. Increase $v$ copies of $M$ to $M+1$. The resulting
partition has largest part $M+1$ of multiplicity exactly $v$, and
its image is $\mu$. The construction is unique since the parts are
unordered. Distinct values of $v$ yield different multiplicities.
\end{proof}

A \emph{Garden of Eden partition} has no predecessor. Hopkins and
Sellers~\cite{HS} counted these partitions in Bulgarian solitaire,
where they are characterized by $\lambda_1-\ell(\lambda)\le-2$.
Hopkins and Kolitsch~\cite{HK} studied the corresponding counts for
operations moving the first $k$ columns to rows. Write $G(n)$ for
the count under top shaving. The difference already appears at $n=3$.
The partition $(1^3)$ has no Bulgarian predecessor, whereas
$\tau(2,1)=(1^3)$.

\begin{proposition}[Generating function]\label{prop:gf}
With empty products interpreted as one,
\begin{equation}\label{eq:garden-gf}
 \sum_{n\ge1}G(n)q^n
 =\sum_{L\ge2}\left(
 \sum_{m=2}^{L}\frac{q^{Lm}}{\prod_{j=m+1}^{L-1}(1-q^j)}
 +\sum_{r=2}^{L-1}\sum_{t=1}^{L-1}
 \frac{q^{L+rt}}{\prod_{j=2}^{r-1}(1-q^j)}
 \right).
\end{equation}
\end{proposition}

\begin{proof}
The single-part partition has predecessor $(1^n)$. If a partition
with at least two parts contains a one, then the value $1$ is admissible.
It therefore suffices to consider partitions with all parts at least two.
Let $L$ be the largest part.
Write $m$ for the multiplicity of $L$.

If $m\ge2$, a smaller part $v$ is admissible exactly when $v\le m$,
while $L$ is admissible exactly when $m-1\ge L$. By
\eqref{eq:pred}, the partitions counted by $G(n)$ in this case have
$2\le m\le L$ and arbitrary remaining parts in $\{m+1,\ldots,L-1\}$.
They contribute the first sum inside the parentheses.

If $m=1$, no smaller part is admissible. Deleting $L$ leaves a
largest part $r$ with $2\le r<L$. Its multiplicity $t$ must satisfy
$1\le t<L$ to make $L$ inadmissible. The remaining parts may be
chosen freely from $\{2,\ldots,r-1\}$, giving the second sum.
\end{proof}

Counting missing images directly confirms \eqref{eq:garden-gf} through
$n=30$, where $G(30)=876$.

Let $p(n)=|\mathcal P(n)|$ with $p(0)=1$. For $n\ge1$ put
$a(n)=p(n)-p(n-1)$. Removing a singleton shows that $a(n)$ counts
partitions with no ones.

\begin{theorem}[Garden of Eden asymptotic]\label{thm:garden}
For $n\ge3$,
\begin{equation}\label{eq:garden-bounds}
 a(n-1)-1\le G(n)\le a(n).
\end{equation}
As $n\to\infty$,
\begin{equation}\label{eq:garden-asymptotic}
 G(n)\sim a(n)\sim\frac{\pi}{\sqrt{6n}}\,p(n).
\end{equation}
More precisely, with $b=\pi/\sqrt6$,
\begin{equation}\label{eq:rate}
 \frac{G(n)}{a(n)}=1-\frac{b}{\sqrt n}+O(n^{-1}).
\end{equation}
Thus almost every partition with no ones has no predecessor, although
the proportion of all partitions with no predecessor tends to zero.
\end{theorem}

\begin{proof}
The upper bound follows from the admissibility of a one.
Consider an image without ones other than $(n)$. Every predecessor
of such an image has no ones, since ones survive unless all piles are
singletons. Each predecessor also has a repeated maximum, since shaving
a unique largest pile creates a singleton.

Increasing one largest part by one gives a bijection from partitions
of $n-1$ without ones to partitions of $n$ without ones having a
unique maximum. In the reverse direction the unique maximum is at
least three for $n\ge3$, so decreasing it by one leaves no ones.
Hence there are $a(n)-a(n-1)$ possible predecessors without ones
and with repeated maximum. Including $(n)$, at most
$1+a(n)-a(n-1)$ of the $a(n)$ partitions without ones are images.
This proves \eqref{eq:garden-bounds}.

For the rate of convergence let $\Delta a(n)=a(n)-a(n-1)$ for $n\ge3$.
We have just seen that $\Delta a(n)$ counts partitions without ones having
a repeated maximum. For $n\ge5$, adjoin a part $2$ to any such partition
of $n-2$. The resulting partition has no ones and the value $2$ is
admissible by Proposition~\ref{prop:pred}. Deleting one $2$ reverses
the construction. Counting images without ones therefore gives
\[
 \Delta a(n-2)\le a(n)-G(n)\le \Delta a(n)+1.
\]

Put $x=n-1/24$. Hardy and Ramanujan~\cite[p.~82, formula~(1.55)]{HR}
allow any fixed error exponent $D>b$. Taking $D=3b/2$ gives
\[
 p(n)=\frac{e^{2b\sqrt{x}}}{4\sqrt3\,x}
 \left(1-\frac{1}{2b\sqrt{x}}\right)+O(e^{3b\sqrt n/2}).
\]
For fixed $0\le j\le4$, expand the quotient at $n-j$ and $n$.
The exponential contributes $\exp(-bj/\sqrt n+O(n^{-3/2}))$,
the factor $x/(x-j)$ contributes $1+j/n+O(n^{-2})$, and the ratio of
the parenthetical factors is $1+O(n^{-3/2})$. Hence
\[
 \frac{p(n-j)}{p(n)}
 =1-\frac{bj}{\sqrt n}+\frac{j+b^2j^2/2}{n}+O(n^{-3/2}).
\]
Taking first and second differences yields
$a(n)/p(n)=b/\sqrt n+O(n^{-1})$ and
$\Delta a(n-i)/p(n)=b^2/n+O(n^{-3/2})$ for $i=0,2$.
The bounds for $a(n)-G(n)$ now give
$(a(n)-G(n))/p(n)=b^2/n+O(n^{-3/2})$.
Division by $a(n)/p(n)$ proves \eqref{eq:rate} and
\eqref{eq:garden-asymptotic}.
\end{proof}

At $n=150$ we obtain $G(150)=3{,}528{,}789{,}808$.
There are $a(150)=3{,}825{,}880{,}113$ partitions without ones. The ratios $G(150)/a(150)$ and
$G(150)\sqrt{900}/(\pi p(150))$ are about $0.92235$ and $0.82484$.

\section{Recurrent partitions and cycle lengths}\label{sec:excess}

\subsection{The maximum excess}\label{sub:excess}
Let $\Em(d)$ be the supremum of $E$ over all recurrent partitions
on all positive decks at cutoff $d$. We will show that it is a
maximum. The main estimate is
$T_{d-1}\le\Em(d)\le T_d-\lceil d/6\rceil$ for $d\ge1$.
The proof compares the ages of the rows in the interior of the Ferrers
diagram with the rows of a staircase.

\smallskip\noindent\emph{Rows at a maximum.}
Fix $d\ge1$.

Work on a cycle extended periodically in both directions.
Let $P$ be the partition of size $E$ obtained by removing the first row
and first column. At a move with largest part $L$ and $m$ selected piles put
\begin{equation}\label{eq:r}
 r=(L-d-1)_+,\qquad w=\bigl(\min(L-1,m)-1\bigr)_+,
 \qquad x_+=\max(x,0).
\end{equation}
The move on $P$ reduces every part at least $\max(1,r)$ by one,
discards zeros and inserts a part of size $w$ if positive. Indeed, the
two candidates for the new largest part are $L-1$ and $m$. The smaller
of these contributes the inserted part after its first cell is removed.
For a tall move put $\delta=(m-d-r)_+$. Then
\begin{equation}\label{eq:loss}
 E'-E=-\delta,\qquad r'=r-1+\delta,\qquad
 w=d-1+\min(r,m-d).
\end{equation}
For a short move $w\le d-1$ and we write
$g=(E'-E)_+=(\min(\ell,L-1)-c)_+$. Set $g=0$ on tall moves and
$\delta=0$ on short moves.

Suppose the maximum excess on the cycle is positive. Choose a state
attaining it immediately after a short
move. Such a state exists since tall moves cannot increase $E$.
Use subscript $t\ge1$ for the input and move $t$ steps \emph{before}
that state, with subscript 0 for the state itself. Thus $r_1=0$.
Since $r$ can fall by at most one per move, $r_t\le t-1$.
For $b_j(P)=\#\{i:P_i\ge j\}$ and $j\ge1$ the rule on $P$ gives
\[
 b_{j+t-1}(P_{t-1})=b_{j+t}(P_t)+\ind_{\{w_t\ge j+t-1\}}.
\]
Iteration, using bounded pile sizes, gives the multiset and its size
\begin{equation}\label{eq:age}
 P_0=\{w_t-t+1:t\ge1,\ w_t\ge t\},\qquad
 E_0=\sum_{t\ge1}(w_t-t+1)_+.
\end{equation}

\smallskip\noindent\emph{Surplus and deficit.}
Compare the summands in \eqref{eq:age} with $k_t=(d+1-t)_+$, whose sum
is $T_d$. Put $v_t=(w_t-t+1)_+$ and define
\[
 S=\sum_t(v_t-k_t)_+,\qquad D=\sum_t(k_t-v_t)_+.
\]

Thus $X:=T_d-E_0=D-S$.

In the window of ages $1,\ldots,d$, put
$R=\sum\delta_t$, $B=\#\{t:\delta_t>0\}$ and
$G=\sum_{t=1}^{d-1}g_t$. Call an input with $\delta>0$ a loss.
We have $R\le G$ by maximality, omitting the oldest move if it is short.
For tall moves with $w\ge d$ and no loss, distinguish two possibilities
\[
 U:\quad d+1\le m<d+r,\qquad V:\quad m=d+r .
\]
Use $U,V$ also for their counts in the window. After a $V$ move,
$r'=r-1$, so the next move is short if $r=1$. For $r\ge2$ the new
threshold is $r$. All $d+r$ selected piles still qualify, as does the
new pile of size $d+r$. Thus $m'\ge d+r+1$ and $\delta'\ge2$.
This loss lies in the window since $r_1=0$.
Let $J$ count the $V$ moves followed by a short move. Thus $V\le J+B$.
Finally let $N$ count tall moves with $w<d$ strictly after a loss
in the same consecutive run of tall moves in the window.

\begin{lemma}[Counting losses and unused deficit]\label{lem:charges}
The loss and gain counts satisfy
\begin{equation}\label{eq:account}
 S+B\le R,\qquad S+U\le R,\qquad R+N+J\le G+N+J\le D .
\end{equation}
\end{lemma}
\begin{proof}
For each $s_t=(v_t-k_t)_+>0$, assign one unit to the first later
move at each level $a=1,\ldots,s_t$. These moves exist since
$s_t\le w_t-d=\min(r_t,m_t-d)-1$. All receiving moves lie inside
the window. Indeed, for $t>d$ and $s_t>0$ we have
$s_t=d+\min(r_t,m_t-d)-t$, so their ages are at most
$t-r_t+a\le d$.

If a move at level $a$ receives $H>0$ units, the earliest contributor
selected at least $d+a+1$ piles. Until this receiving move all subsequent
selection thresholds are at least $a+2$. Those piles, and the $H$
distinct newborn piles from the contributing moves, still have size
at least $a+1$. Thus $\delta\ge H+1$. Every other loss contributes
at least one, giving $S+B\le R$.
Repeat the count, now assigning one extra unit from each $U$ move
to level $m-d<r$. This is level $s_t+1$, including when $s_t=0$. The earliest contributor now guarantees
at least $d+a$ original piles, so $\delta\ge H$ with the enlarged
count, giving $S+U\le R$.

For the last inequality reserve one unit of deficit at each $j\le d$
with $v_j=0$. What remains at $j$ is
$p_j=\min((d-w_j)_+,d-j)$. The last gain $g_1$, if positive, leaves
at most $d+1-g_1$ piles and hence at most $d-g_1$ rows in $P$.
Thus the reserved units cover $g_1$.

For the other gains process the indices $2\le t\le d-1$ in decreasing
order. This range is empty when $d\le2$.
With initial balance $b=0$, put $h=b+g_t$ and replace $b$ by
$(h-p_{t-1})_+$. Before each step $b>0$ implies $\ell_t\le d-b$.
Indeed when $h>0$, the next length satisfies $\ell_{t-1}\le d+1-h$,
using $\ell'\le\ell+1-g$ for a carried balance and $c+1\le d+1-g$
for a fresh gain. Therefore $w_{t-1}\le d-h$, and the payment is
at least $\min(h,d-t+1)$. If a balance remains, at least one unit was
paid, proving the invariant. At the final payment $\ell_1\ge2$ since
$E_0>0$, so $p_1$ pays the entire balance.

Every position used for a payment from $p_j$ has $\ell_j\le d$.
The $N$ moves occur after a loss, where length has already exceeded
$d+1$ and continues to increase until the next short state. Each has
$j\le d-1$ and $p_j\ge1$. Each of the $J$ following short moves has
$L=d+1$, $\ell\ge d+2$ and $p_j=1$. These two disjoint sets of unused
units give the extra $N+J$ in \eqref{eq:account}.
\end{proof}

\Needspace{8\baselineskip}
\begin{theorem}[Excess of recurrent partitions]\label{thm:excess}
We have $\Em(0)=\Em(1)=0$, $\Em(2)=2$ and $\Em(3)=4$.
For every $d\ge1$,
\begin{equation}\label{eq:ex-bounds}
 T_{d-1}\le\Em(d)\le T_d-\lceil d/6\rceil .
\end{equation}
For even $d\ge2$ the lower bound improves to $d^2/2$.
In particular, $\Em(d)=d^2/2+O(d)$.
\end{theorem}

\begin{proof}
At $d=0$ all recurrent partitions are hooks by Theorem~\ref{thm:clock}.
Let $d\ge1$ and use the notation of Lemma~\ref{lem:charges} for a
cycle with positive maximum excess.
The number of tall moves strictly after the first loss in their own
tall run is at least $R$. In fact, starting at that first loss with
level $r_*$, the number of subsequent tall moves before the next
short state is $r_*-1$ plus the losses summed over that run.
Among these moves at most $N$ have $w<d$, at most $U$ are
of type $U$, and at most $B$ are losses. At most $B$ are of type $V$, since each segment
strictly after a loss up to and including the next loss or up to the
end of the tall run contains at most one. Therefore
\[
 S+U\le R\le N+U+2B,\quad S\le N+2B,\quad
 N+J+\max(B,U)\le X .
\]
Every short move contributes at least one unit to $D$. The same is
true of every tall move with $w<d$. Counting all $d$ positions gives
\[
 d\le D+U+J+2B
 \le (X+N+2B)+(X-N-J)+J+2B
 \le6X .
\]
This gives the upper bound in \eqref{eq:ex-bounds} since $X$ is
integral. It also holds for cycles of zero excess. In particular the
set of recurrent excesses is a bounded nonempty set of integers.

\smallskip\noindent\emph{The exceptional upper bound at $d=3$.}
Let $d=3$. If $E$ varies along a cycle, choose a move from $y$ that
increases $E$ to its maximum there. Its input is short, with
$1\le c(y)\le L-2$, where $L=y_1$. The first inequality holds
because the image of the all-ones state is a hook. Since
$E(y)\le(c(y)-1)(L-1)$, Lemma~\ref{lem:short} bounds the maximum by
$c(y)(L-2)\le4$.

Suppose instead that $E$ is constant and at least five. On every
short state $y$ we have $c(y)=\min(\ell(y),y_1-1)\le3$.
The preceding rectangle bound forces $y_1=4$ and $c(y)=3$, and
the nonsingletons are $(4,4,4)$ or $(4,4,3)$. Their image has four
nonsingletons and at most one two. It must be tall. Its largest pile
drops by one at every tall move, since $E$ is constant.
Until the last tall input, the selection threshold is at least three,
so the number of nonsingletons cannot decrease. That last input has
maximum five and at most four nonsingletons by Lemma~\ref{lem:count}.
Thus every earlier tall move selected only one pile and created no
two. The last move shaves all four nonsingletons, losing at most one
to size one and creating a new four. The returning short state has at
least four nonsingletons, a contradiction.

\Needspace{4\baselineskip}\smallskip\noindent\emph{Lower bounds and equality cases.}

The staircase $(d+1,d,\ldots,1)$ is short and fixed, with excess
$d(d-1)/2$. For $d=2k\ge2$ consider the two partitions
\begin{equation}\label{eq:even}
 A=\bigcup_{j=0}^k(2j+1,2j+1),\qquad
 B=(2k+2)\cup\bigcup_{j=1}^k(2j,2j)
\end{equation}
of $2(k+1)^2$. The short move
from $A$ gives $B$. At $B$ the cutoff is two and every pile is shaved,
giving $A$ again. Both states have excess $2k^2=d^2/2$.
This gives equality in the upper bound at $d=2$. At $d=1$ both bounds equal zero. For $d=3$, direct
iteration gives $\tau_3^{10}((6,3,3))=(6,3,3)$, and the excess
of this recurrent partition is $12-6-3+1=4$.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}\label{cor:hooks}
For $d=0$ and $d=1$ every recurrent partition is a hook.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:excess} and the characterization following
\eqref{eq:excess}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Constant excess and a restriction on counterexamples}
For $r\ge1$ the selected count is $m=1+b_r(P)$, since the largest pile
is always selected. We first determine how large the excess can be
when it does not vary around a cycle.

\begin{theorem}[Exact maximum on constant-excess cycles]\label{th:constant}
Let $E_{\rm c}(d)$ be the maximum over all decks restricted to cycles on
which the excess is constant. For $d\ge1$,
\begin{equation}\label{eq:const}
 E_{\rm c}(d)=T_{d-1}+
 \begin{cases}
 d/2,&2\mid d,\\
 d/3,&d\equiv3\pmod6,\\
 0,&d\equiv1,5\pmod6 .
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
We may take $d\ge3$ by Theorem~\ref{thm:excess}. Set $q=w-d+1$.
A positive $q$ requires a tall move with $m\ge d+1$. If this occurs
at $r\ge2$, all these piles and the new pile survive with size at
least two until the first input with $r=1$, causing a strict loss there.
Thus only $r=1$ permits $q>0$, and then $q=1$.
Immediately after any short move \eqref{eq:age} becomes
\[
 P=\{d-t+q_t:1\le t\le d,\ d-t+q_t>0\}.
\]
Here $q_1$ is from the short move itself. Since positive $q_t$ are
nonadjacent and $q_1\le0$, this gives $E\le T_{d-1}+\lfloor d/2\rfloor$.

Suppose $d$ odd and $E>T_{d-1}$. There must be tall moves.
Take the first short input following some tall run. It has $L=d+1$.
If $\ell\le d+1$, all later states remain short because their next lengths are $c+1\le d+1$ by constancy of the excess.
Hence $\ell=d+1+R$ with $R\ge1$, and $c=d$.
The next image has length $d+1$. The $R$ subsequent tall moves
all decrease the largest part by one and increase length by one,
leaving another short input with $L=d+1$ and the same $\ell$.
Thus each block has levels $0,R,R-1,\ldots,1$ with fixed $R$.
In the age formula the only possible positive $q_t$ occur at
$t\equiv2\pmod{R+1}$. At every state immediately following a short
move, $b_a(P)\le d-a+1$ for $1\le a\le d$,
with equality requiring $q_{d-a+1}=1$.

If $R=1$, at every tall input $b_1(P)\le d-1$ since $d$ is odd.
Thus $m\le d$, impossible for a positive $q$.
If $R=2$ and $3\mid d$, the positions above give the bound $d/3$.
If $R=2$ and $3\nmid d$, then $q_{d-1}\le0$ so $b_2(P)\le d-2$.
Thus the first tall move of every block has $m\le d-1$,
giving $q_{3j}\le-1$. This cancels each possible positive
at $3j-1$ except possibly $t=d$ when $d\equiv2\pmod3$.
For strict excess all complete pairs must cancel exactly and $q_d=1$.
As $d\ge5$ and $3j\le d-2$ for these pairs, this forces
$q_{3j}=-1$ throughout the window, and $b_1(P)=d$.
Indeed all intervening short moves have $q=0$.
The first tall move then has $m=d-1$ by applying the same argument
at the next block. It increases the number of interior parts to $d+1$
since its level is two. The next move at level one would then lose
excess, a contradiction.

Suppose $R\ge3$. At a level $r=3$ or $4$ with $r\le d$,
$m=d$ is impossible, since the following move at $r-1\ge2$ would
select at least the same $d$ piles and the new pile.
Thus $q\le-1$ at these levels. When $R=3$ and $d\ge5$,
we even have $q\le-2$ at level three since $q_{d-2}\le0$
implies $b_3(P)\le d-3$. In the age formula each possible positive
at $2+j(R+1)$ except the oldest is canceled by the deficit two
positions later at level three. For $d\ge7$, the additional unit
at position four if $R=3$, or position five if $R\ge4$, cancels
the oldest possible positive as well. For $d=5$ position four
alone suffices. For $d=3$ the initial counting argument already
gives the desired bound $T_2+1$.

The staircase and the even two-cycle in \eqref{eq:even} give the stated lower bounds
except when $d=3k$ is odd. In fact for any $d=3k\ge3$ take
$L=d+3$, $\ell=d+1$ and interior
\[
 P=\{d-t+\ind_{\{t\equiv2\pmod3\}}:1\le t<d\}.
\]
Then $b_1=b_2=d-1$, $b_3=d-3$. At the successive levels $2,1,0$
the selected counts are $d,d+1,d+3$. The interior loses one from
every positive part on each step and receives $d-1,d,d-1$,
respectively. Just before the short move there are $d$ nonsingletons
by the value of $b_3$. This restores $L,\ell,P$ and gives a cycle
of least period three with constant excess $T_{d-1}+k$ on
$n=T_{d-1}+k+2d+3$ cards.
\end{proof}

\Needspace{8\baselineskip}
\begin{proposition}[A necessary condition for larger excess]\label{pr:limited}
For $d\ge1$, on any cycle satisfying $w\le d$ on every move one has
$E\le\lceil d^2/2\rceil$. In particular, a counterexample to the
even-cutoff conjecture must have some move with $L\ge d+3$ and
$m\ge d+2$.
\end{proposition}
\begin{proof}
Assume $d\ge3$. Take a state of positive maximum excess immediately after a short move.
Index the last $d$ moves chronologically by $i=0,\ldots,d-1$.
Put $q_i=w_i-d+1\le1$, $v_i=(i+q_i)_+$,
$z_i=\ind_{\{v_i=0\}}$, $D_i=\min(i+1,1-q_i)$,
and $C_i=2D_i-z_i$. The age formula has no older terms, so
\[
 2E-d^2=\sum_i(1-C_i)-\sum_i z_i .
\]
Write $g_i$ for the positive part of a short gain and $\delta_i$
for the magnitude of a tall loss, taking both to be zero elsewhere.
Maximality gives $\sum_{i=1}^{d-1}g_i\ge\sum_{i=0}^{d-1}\delta_i$
since a short move at index zero may be omitted, and otherwise $g_0=0$.
Moreover $\sum z_i\ge g_{d-1}$ since the final short move, if it
gains, leaves at most $d+1-g_{d-1}$ piles.

We use some of the $C_i$ to cover the other gains.
Set $b_0=b_1=0$, $p_0=0$. For $1\le i\le d-1$ put
\[
 p_i=\min(b_i,i+\ind_{\{i\text{ tall}\}}),\qquad
 b_{i+1}=b_i-p_i+g_i .
\]
Whenever $b_i>0$, one has $\ell_i\le d+1-b_i$, improved to
$\ell_i\le d-b_i$ if the preceding move was tall.
Indeed, a fresh gain leaves at most $d+1-g_i$ piles.
If a balance is carried over, at least one unit was paid, or two on
a tall move, and $\ell_{i+1}\le\ell_i+1-g_i$.
The final input has at least two piles since the maximum is positive,
so the last payment clears the balance before adding $g_{d-1}$.
Hence $\sum p_i=\sum_{i=1}^{d-2}g_i$.

We bound the adjusted scores $s_i=1-C_i+p_i$.
For short moves $s_i\le0$, improved to $s_i\le-1$ if the preceding
move in the window was tall. Indeed $q_i\le0$ and
$q_i\le\ell_i-d$. Hence $D_i\ge\max(1,p_i)$, and $D_i\ge p_i+1$
after a tall move. When $z_i=1$, use $D_i=i+1$ and $p_i\le i$.
For tall moves $D_i\ge p_i$ by the same length bound, and
$C_i-p_i\ge\min(i,1-q_i)$.

Split the tall moves into blocks ending at each visit to $r=1$.
A loss is possible only at $r=1$, by $w\le d$, so a block of
length $R$ has levels $R,R-1,\ldots,1$.
For a block starting at $I\ge1$ we claim $\sum s_i\le1$.
The preceding move has $r\le1$, so the age formula applies to the
interior at the start of this block, since in its proof $r_t\le t$ suffices.
Thus at most $d-a+1$ interior parts have size at least $a$ for
$1\le a\le R$. At offset $j$ at most $j$ further interior parts
have been added, so
\[
 q_{I+j}\le m_{I+j}-d\le 2-R+2j.
\]
Therefore $C_{I+j}-p_{I+j}\ge\min(I+j,(R-1-2j)_+)$.
If $I=1$, then $p_I=0$ and the first bound improves to
$C_I-p_I\ge\min(2,R-1)$ when $R\ge2$.
Consequently each positive term of the list
$R-1,R-3,\ldots$ contributes at least two, except that a terminal one
contributes at least one. This totals $R-1$, as claimed.

For a block starting at zero, the bound is instead $1+\delta_*$,
where $\delta_*$ is the loss at its end.
There are no payments in that block and only $q_i=1$ can contribute
a positive score. If $H$ such moves occur before its terminal move,
at least $d+1$ piles selected at the first such move and $H$ distinct
new piles still have size at least two at the terminal input, since
the intervening selection thresholds are at least three.
Thus $\delta_*\ge H$.

Let $B$ count positive losses and $J$ count short moves preceded in
the window by a tall move. There are $J+B$ blocks because the final
move is short. Summing the scores gives
\[
 \sum_i s_i\le B+\delta_*\le1+\sum_i\delta_i,
\]
where $\delta_*=0$ if no block starts at zero. Indeed when
$\delta_*>0$, the other $B-1$ losses contribute at least one each.
Subtracting the payments and the reserved zeros gives $2E-d^2\le1$.
The cases $d=1,2$ also follow directly from Theorem~\ref{thm:excess}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Cycle lengths and the Bulgarian range}

\begin{proposition}[Length of a cycle]\label{prop:length}
For each short $\sigma$ we have $\ell(R_d(\sigma))=c(\sigma)+t_d(\sigma)$.
Every cycle $Z$ of $\tau_d$ satisfies
\begin{equation}\label{eq:length}
 |Z|=\sum_{\sigma\in Z\cap S_d}u(\sigma).
\end{equation}
\end{proposition}

\begin{proof}
Starting at $\sigma$, the first move leaves $c(\sigma)+1$ parts and
each of the next $t_d(\sigma)-1$ moves increases the length by one.
This proves the first assertion. The first return permutes $Z\cap S_d$
cyclically. The successive return times sum to $|Z|$, so
\[
 |Z|=\sum_{\sigma\in Z\cap S_d}\bigl(\ell(R_d(\sigma))-c(\sigma)\bigr)
     =\sum_{\sigma\in Z\cap S_d}\bigl(\ell(\sigma)-c(\sigma)\bigr).
 \qedhere
\]
\end{proof}

For $d\ge n-1$ every partition is short. Thus on any cycle of Bulgarian
solitaire the average number of singletons per state is one.

\begin{theorem}[Coincidence of recurrent cycles]\label{th:bg}
If $d\ge1$ and $n\le3d$, then $\tau_d$ and $\beta$ have the same
recurrent cycles, with the same transitions.
\end{theorem}
\begin{proof}
Suppose a cycle contains a tall state. Start just after a tall move
returning to a short state $y$, so $L(y)=d+1$. Let $h$ be the number
of further short-to-short moves before the next short state whose image
is tall. This last short state has at least $d+2$ piles. If $h\ge2$,
at least $d$ of those piles survived the preceding two Bulgarian moves,
so each formerly had size at least three. This requires $n\ge3d$.
At equality those $d$ piles of size three exhaust the earlier deck.
This exceptional state $(3^d)$ is never recurrent. For $d\ge5$ it
has no predecessor under either rule. A tall predecessor for $\tau_d$
would leave a part at least $d+1$, and a Bulgarian predecessor would
need three piles to create a new three and at least $d-1$ surviving
old piles. For $1\le d\le4$ direct iteration of $(3^d)$ under each
rule gives, respectively, preperiod and period $(1,1),(4,1),(4,4),(4,5)$.
This rules out $h\ge2$.

If $h=1$, we need $c(y)\ge d+1$, forcing $n\ge d+1+2d=3d+1$.
Thus $h=0$ at every return. Each short state has largest pile $d+1$
and at least $d+2$ piles. It has $c\le d-1$ since otherwise
$n\ge(d+1)+(d-1)+(d+1)=3d+1$, counting the first pile, the extra
cards of the other nonsingletons and the first card of each other pile.
Its excess strictly increases. No tall move can decrease the excess
here, since $m\ge L\ge d+2$ on a tall move would require at least
$(d+2)+2(d+1)>3d$ cards. This contradicts periodicity.

Conversely, a Bulgarian cycle with a pile of size at least $d+2$ must
at some point have had at least $d+2$ piles, since every pile is
eventually replaced. Applying the two-predecessor argument above
again would give either $n>3d$ or the excluded state $(3^d)$.
Thus all Bulgarian cycles are short and are preserved.
\end{proof}

\subsection{An exact formula for the intermediate values}
Fix $n$. For each partition $\lambda$ and each index $m$ at the end
of a block of equal parts, draw the edge that shaves the first $m$
piles. Its allowed integer cutoffs form
\begin{equation}\label{eq:edge-interval}
 I(\lambda,m)=[L-\lambda_m,L-\lambda_{m+1}-1]\cap\mathbb Z
\end{equation}
if $m<\ell$, and $[L-\lambda_\ell,\infty)\cap\mathbb Z$ otherwise.
Retain parallel edges. For each simple directed cycle $\gamma$, taken
up to rotation, intersect all its intervals to obtain $I_\gamma$.
The polynomial recording the cycle lengths with multiplicity is
\begin{equation}\label{eq:poly}
 B_{n,d}(z)=\sum_{\gamma:\ d\in I_\gamma}z^{|\gamma|}.
\end{equation}
Indeed these intervals encode exactly the inequalities selecting the
first $m$ piles. At a fixed $d$ precisely one outgoing edge per vertex
survives. The coefficients can therefore be updated by adding one at
the left endpoint of each nonempty interval and subtracting one just
past its right endpoint when finite. A particular labelled cycle
persists on a single interval, even though the total number of cycles
need not vary monotonically.

\Needspace{8\baselineskip}
For example, at $n=16$ the complete lists obtained by applying these
inequalities to the partitions of 16 are
\begin{center}\normalfont
\begin{tabular}{@{}cclllll@{}}
\toprule
$d$ & 0 & 1 & 2 & 3 & 4 & $\ge5$\\
\midrule
Lengths & 16 & 14 & $10,11$ & 6 & $2,3,8$ & 6\\
\bottomrule
\end{tabular}
\end{center}
Only $d=5$ in the final column needs a direct calculation, by
Theorem~\ref{th:bg}. Thus a cycle count can both increase and decrease,
and so can the greatest cycle length.

\Needspace{8\baselineskip}
\subsection{Recording only the exits from tall runs}
Let $D(n)$ be the least nonnegative integer from which every cutoff has
exactly the Bulgarian cycles, including their transitions. Write
$n=T_k+a$, $0\le a\le k$, and put $b=k-1+\ind_{\{a>0\}}$.
Let $B_n(z)$ be the polynomial counting Bulgarian cycles by length,
with one monomial per cycle.

We recall the binary rotation description of Brandt~\cite{Brandt}.
Add a word of length $k+1$ and weight $a$ coordinatewise to
$(k,k-1,\ldots,1,0)$, deleting a final zero. The Bulgarian move
rotates the word. For completeness, give a cell in row $i$, column $j$
weight $i+j$. Prepending the new row preserves total weight before
sorting, and a strict inversion decreases it on sorting. On a cycle
there are therefore no inversions. The rows occur in order of age,
with the youngest first. At time $t$ the row born $j$ moves ago has
size $(b_{t-j}-j+1)_+$, where $b_t$ is the pile count at time $t$.
Positive sizes form an initial segment in age.

Let $l,h$ be the minimum and maximum of $b_t$ on the cycle. At a
minimum the row of age $l+1$ has vanished, so $b_{t-l-1}=l$.
At a maximum the row of age $h$ survives, so $b_{t-h}=h$.
Periodicity makes both progressions two-sided, with steps $l+1$ and $h$. If $h\ge l+2$, a maximum can be followed by
a minimum at distance less than $g=\gcd(l+1,h)$, by taking the least
nonnegative difference of the progressions modulo $g$. But $h-l\ge g+1$,
and $b_t$ drops by at most one per step, since the new row precedes
the shortened previous birth. This is impossible. Hence $h\le l+1$,
and the row formula gives the stated binary representation.
In particular all Bulgarian cycles have maximum pile size $b+1$
at some point and no larger pile at any time.

We can evaluate \eqref{eq:poly} without building the graph of all
partitions. For $d\ge1$ take the following partitions without ones,
called cores, of mass at most $n$. Append ones to bring their mass
to $n$ and let $\mathcal R_{n,d}$ be the resulting set.
\begin{equation}\label{eq:exits}
 (d+1),\qquad
 (d+1,m,W),\quad 2\le m\le d+1,\quad
 W_i\in\{2,\ldots,m\},\quad \#W\le m-1 .
\end{equation}
Here $W$ is a partition and may be empty. Every exit from a tall run
belongs to this set. The last tall input has maximum $d+2$ and
shaves all nonsingletons. If there are $u\ge2$ of them, the image
has a $d+1$, a new $u$, and at most $u-1$ further nonsingletons.
Taking the second largest part as $m\ge u$ proves the claim.
For $u=1$ the core is $(d+1)$.
The number of vertices is at most
\[
 \min\left(p(n-d-1),\ 1+\sum_{j=1}^d\binom{2j}{j}\right)
\]
with $p(0)=1$ and $p(s)=0$ for $s<0$. The first estimate removes
one largest pile, and the second counts multiplicities in $W$.

From each vertex iterate until the first tall input, then continue
to its first short successor. Draw an edge to this exit with weight
equal to the total elapsed time. If the short trajectory repeats
before any tall visit, draw no edge. Let $H_{n,d}(z)$ sum
$z^{\text{total weight}}$ over the directed cycles of this partial map.
\begin{theorem}[Cycles from exits and the least Bulgarian cutoff]\label{th:cut}
The polynomial recording all cycle lengths with multiplicity is
\begin{equation}\label{eq:exitpoly}
 B_{n,0}(z)=z^n,\qquad
 B_{n,d}(z)=\ind_{\{d\ge b\}}B_n(z)+H_{n,d}(z)\quad(d\ge1).
\end{equation}
For $n=1,2$ we have $D(n)=0$. For $n\ge3$,
\begin{equation}\label{eq:cut}
 D(n)=1+\max\Big(\{b-1\}\cup
 \{d:b\le d\le\lfloor(n-1)/3\rfloor,\ H_{n,d}\ne0\}\Big).
\end{equation}
\end{theorem}
\begin{proof}
The case $d=0$ follows from Theorem~\ref{thm:clock}. An entirely
short cycle is Bulgarian, and the rotation description shows that
all such cycles are included exactly when $d\ge b$. All cycles with
a tall state visit the specified exits. Their consecutive visits
correspond bijectively to the edges of one directed cycle, whose
total weight is the original period. Conversely every directed cycle
expands into such a trajectory, and its first vertex is an actual
exit by its incoming edge. This proves \eqref{eq:exitpoly}.

For $n\ge3$, there is a Bulgarian state of spread $b$ on a cycle.
Use the staircase for $a=0$. Otherwise set the first bit and leave
the $k$th bit zero. This is possible for $k\ge2$ and $a\le k$.
At $d<b$ all singletons at this state survive. Since no shaved
pile vanishes, the resulting length is $\ell+1$, strictly above the
Bulgarian output length $c+1$. This gives $D(n)\ge b$.
For $d\ge b$ the only obstruction is an additional cycle. There is
none for $n\le3d$ by Theorem~\ref{th:bg}. This proves
\eqref{eq:cut}. The two smaller decks are immediate.
\end{proof}

The coefficients of $B_n$ can be calculated without listing words.
For $p\mid k+1$, there are $\binom{p}{ap/(k+1)}$ words fixed by
rotation through $p$ positions, with a nonintegral lower argument
giving zero. Subtract the points of smaller least periods dividing
$p$, then divide by $p$ to count orbits.
Comparing adjacent polynomials in \eqref{eq:exitpoly} detects every
change in the multiset. For $n=16,20,30,32,39,40,50$, respectively,
\eqref{eq:cut} gives $D(n)=5,6,7,8,9,9,11$.
Even a single edge can require many moves to evaluate.

\Needspace{8\baselineskip}
\subsection{A sublinear upper bound}
\begin{lemma}\label{lem:survive}
At any recurrent state, the number of piles of size at least $r+2$
is at most $2\sqrt n$. 
\end{lemma}
\begin{proof}
At age $j$ the selection threshold was at most $r+1+j$, since the
maximum decreases by at most one per step. A pile of size at least
$r+2$ today that already existed $h$ steps ago was shaved at every
one of these steps. This follows backwards since its size just after
the move of age $j$ is at least $r+1+j$. At most $h$ piles were
born in that time. Hence the count is at most
$h+n/(r+2+h)\le2\sqrt n$ for $h=\lfloor\sqrt n\rfloor$.
\end{proof}

\begin{theorem}[Growth bound for the Bulgarian cutoff]\label{th:log}
Along any sequence $d\to\infty$ admitting a cycle with a tall state,
\begin{equation}\label{eq:log}
 n\ge \tfrac12 d\log_2 d-O(d\log_2\log_2 d).
 \qquad\text{Consequently}\qquad D(n)\le (2+o(1))\frac n{\log_2 n}.
\end{equation}
\end{theorem}
\begin{proof}
It suffices to consider $n\le d\log_2 d$. By Lemma~\ref{lem:survive}
every short state has $c\le2\sqrt n=o(d)$. If two consecutive states
are short, the latter has at most $2\sqrt n+1$ piles, so its image
is again short. Induction would exclude tall states on that cycle.
Thus every short state is an exit, with $L=d+1$ and $\ell\ge d+2$.
Its gain is $d-c$. By periodicity some short input is followed by a
tall run with total loss at least $d-c$.

Ignore any initial descent of the new leader above $2d$, where only
that leader moves and there is no loss. The remaining run starts
with $r_0\le d-1$ and at most $c+1$ nonsingletons.
At an input of level $r$, let $S'$ denote the cumulative preceding
loss in this run. The elapsed time is $r_0-r+S'$ by the recursion for
$r$. There is at most one new nonsingleton per move. Therefore
\[
 m\le c+1+r_0-r+S'\le d+c-r+S',\qquad
 \delta\le c+S'.
\]
After $j$ positive losses their sum is at most $c(2^j-1)$.

Stop just after the first loss that brings the total to at least
$u=d/\log_2 d$. It exists for large $d$. The number of positive
losses so far satisfies
\[
 j\ge\log_2(1+u/c)\ge\tfrac12\log_2 d-O(\log_2\log_2 d).
\]
At the first loss, $m>d$ piles of size at least $r+1$ were selected,
so its level was at most $n/d$. Between this input and the input of
the stopping move fewer than $n/d+u$ steps elapsed, by the same
recursion. Each loss created a different pile of size at least $d+2$.
Even the earliest of them still has size at least $d+2-n/d-u$ when
we stop. Summing these sizes proves the first assertion.

For the second assertion, $b=O(\sqrt n)$ in \eqref{eq:cut}.
If $D(n)>b$ then $d=D(n)-1$ admits a tall cycle.
When $d<n/(\log_2 n)^2$ the result is immediate. Otherwise
$\log_2 d\sim\log_2 n$ and the first assertion applies.
\end{proof}

\Needspace{8\baselineskip}
\section{The core map and the stabilization threshold}\label{sec:cores}

\subsection{Removing singletons}

\begin{definition}[Cores]\label{def:core}
A \emph{core} is a possibly empty partition with all parts at least two.
Write $\core(\lambda)$ for the result of deleting all ones from $\lambda$.
For a core $C$ let $\#C$ be its number of parts. For $n\ge\max\{1,|C|\}$
put
\begin{equation}\label{eq:pad}
 C[n]=C\cup(1^{n-|C|}),\qquad s(C)=|C|-\#C,\qquad
 \ell(C[n])=n-s(C).
\end{equation}
A core is \emph{small} if it is empty or its largest part is at most $d+1$.
Thus $C[n]$ is short exactly when $C$ is small. Set $E(\varnothing)=0$.
Then $E(C[n])=E(C)$ for all allowable $n$.
For a core $X$ that is not small, set
$\hd(X)=\core(\tau_d(X))$, regarding $X$ as a partition of $|X|$.
\end{definition}

\begin{lemma}[Inert singletons]\label{lem:inert}
If $\lambda$ is tall, then
$\core(\tau_d(\lambda))=\hd(\core(\lambda))$.
\end{lemma}
\begin{proof}
Deleting the singletons preserves the largest pile and all the piles
selected by a tall move. The new pile is therefore unchanged, and the
two images agree after deleting singletons.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Exit from a tall core]\label{lem:exit}
For every core $X$ with largest part at least $d+2$ there is a least
$e\ge1$ such that $\hd^{\,e}(X)$ is small. Denote this first small core
by $\Omega_d(X)$.
\end{lemma}
\begin{proof}
Apply Corollary~\ref{cor:short} to $X$ as a partition of $|X|$.
Lemma~\ref{lem:inert} identifies its successive cores with the iterates
of $\hd$ up to and including the first short state.
\end{proof}

\begin{definition}[The finite core map]\label{def:map}
For a small core $C$ let $\kappa(C)$ consist of the parts $C_i-1$ for
$C_i\ge3$. Define
\begin{equation}\label{eq:map}
 F_d(C)=
 \begin{cases}
  \core((d+1)),&\kappa(C)=\varnothing,\\[2pt]
  \Omega_d\bigl((d+\kappa(C)_1)\cup\kappa(C)\bigr),&
       \kappa(C)\ne\varnothing.
 \end{cases}
\end{equation}
Here $(d+\kappa(C)_1)$ denotes a one-part partition. We use the same
symbol for the restriction of this rule to
\begin{equation}\label{eq:finite}
 \Bcal_d=\{C:C\text{ is a small core and }\#C\le d+2\}.
\end{equation}
\end{definition}

Although the number of parts of a general small core is unrestricted,
every image in \eqref{eq:map} belongs to $\Bcal_d$. In the second case,
$d+\kappa(C)_1\ge d+2$, and Lemma~\ref{lem:count} applies to the last
tall move in the exit process. The first case is immediate, including
$F_0(\varnothing)=\varnothing$. Thus $F_d:\Bcal_d\to\Bcal_d$ contains
all periodic orbits of the rule. The $d$ multiplicities of the parts
$2,\ldots,d+1$ sum to at most $d+2$. Adding one slack variable gives
\begin{equation}\label{eq:cardinality}
 |\Bcal_d|=\binom{2d+2}{d+2}.
\end{equation}
For a fixed positive $n$, the actual first return on cores is
\begin{equation}\label{eq:actual}
 F_{d,n}(C)=\core(R_d(C[n])),\qquad
 C\in\Bcal_d(n):=\{C\in\Bcal_d:|C|\le n\}.
\end{equation}
Lemma~\ref{lem:count} shows that $F_{d,n}$ maps $\Bcal_d(n)$ to itself
and that all recurrent short states have their cores in this set.

\begin{lemma}[One round]\label{lem:round}
Let $\sigma=C[n]$ be short and $N=\ell(\sigma)$. If $N\ge2d$, then
\begin{equation}\label{eq:round}
 R_d(\sigma)=F_d(C)[n].
\end{equation}
\end{lemma}
\begin{proof}
Write $\kappa=\kappa(C)$ and let $a$ be the number of twos in $C$.
The first move gives
\begin{equation}\label{eq:beta-core}
 \beta(\sigma)=(N)\cup\kappa\cup(1^a).
\end{equation}
When $\kappa$ is empty, $N\ge d+1$ since $N\ge1$ and $N\ge2d$.
Only the largest pile is shaved until it reaches size $d+1$, when the
partition is short. This includes the case $N=d+1$, with no tall moves.

Otherwise $2\le\kappa_1\le d$. Put $h^*=d+\kappa_1$, so that
$d+2\le h^*\le2d\le N$. While the largest pile has size $H>h^*$,
the cutoff $H-d$ exceeds $\kappa_1$, and only that pile is shaved.
It follows by induction that
\[
 \tau_d^j(\beta(\sigma))=(N-j)\cup\kappa\cup(1^{a+j})
 \qquad(0\le j\le N-h^*).
\]
All these states are tall. For $N=h^*$ this list consists only of
$\beta(\sigma)$. The remaining tall moves start from the core
$(h^*)\cup\kappa$ and end at $F_d(C)$ by Lemmas~\ref{lem:inert}
and~\ref{lem:exit}. Restoring the singletons to give total size $n$
proves \eqref{eq:round}.
\end{proof}

\subsection{Eventual cycle lengths}\label{sub:affine}

List the short states of a cycle in order and replace them by their cores.
We call the resulting ordered list, taken up to cyclic rotation, its
\emph{sequence of short cores}. For fixed $n$, padding by
\eqref{eq:pad} recovers the short states uniquely. Consequently the
sequences of short cores are exactly the periodic orbits of $F_{d,n}$.
Here and below an orbit of period $p$ lists its $p$ distinct states once.

\Needspace{8\baselineskip}
\begin{theorem}[Eventual affine cycle lengths]\label{thm:main}
Let
\begin{equation}\label{eq:U}
 U(d)=\begin{cases}
 1,&d=0,\\
 13,&d=3,\\
 T_d+3d-\lceil d/6\rceil,&d\ge1,\ d\ne3 .
 \end{cases}
\end{equation}
For $n\ge U(d)$ the periodic orbits of $F_{d,n}$ and $F_d$ coincide.
In particular, each periodic orbit $(C_1,\ldots,C_p)$ of $F_d$ yields
exactly one cycle $Z$ of $\tau_d$ on $\mathcal P(n)$, and every cycle
arises in this way. In the order of visits, the short states of $Z$ are
$C_1[n],\ldots,C_p[n]$, and
\begin{equation}\label{eq:cycle-affine}
 |Z|=\sum_{j=1}^p u(C_j[n])=pn-\sum_{j=1}^p|C_j|.
\end{equation}
\end{theorem}

\begin{proof}
We first give bounds independent of the deck size. For any recurrent short
state $\sigma=C[n']$, Lemma~\ref{lem:count} and Theorem~\ref{thm:excess}
give
\begin{equation}\label{eq:smass}
 \#C\le d+2,\qquad
 s(C)=(\sigma_1-1)+E(\sigma)\le d+\Em(d),\qquad
 |C|\le\min\{2s(C),s(C)+d+2\}.
\end{equation}
The first bound on $|C|$ uses $\#C\le s(C)$, since each part is at
least two. These bounds also hold for the empty core.

To apply \eqref{eq:smass} to an arbitrary periodic orbit
$(C_1,\ldots,C_p)$ of $F_d$, choose $n'\ge\max_j|C_j|+2d+1$.
Lemma~\ref{lem:round} gives $R_d(C_j[n'])=C_{j+1}[n']$ with cyclic
indices. All $C_j[n']$ are therefore recurrent, proving the bounds for
the periodic cores of $F_d$ as well.

For $d\ge2$ we have
\[
 s(C)+2d\le \Em(d)+3d\le U(d),\qquad |C|\le s(C)+d+2\le s(C)+2d.
\]
Here we used $\Em(3)=4$ when $d=3$ and \eqref{eq:ex-bounds}
otherwise. For $d=1$ the bounds give $s(C)\le1$ and $|C|\le2$.
For $d=0$ only the empty core occurs.
Thus for $n\ge U(d)$ all these cores satisfy
\[
 |C|\le n,\qquad n-s(C)\ge 2d.
\]
By Lemma~\ref{lem:round} the two maps agree on every periodic core of
either map. Their periodic orbits therefore coincide. Distinct orbits
give disjoint sets of short states, and every cycle visits a short state
by Corollary~\ref{cor:short}. Formula~\eqref{eq:cycle-affine} follows
from Proposition~\ref{prop:length}.
\end{proof}

Let $n_1(d)$ be the least positive integer $t$ such that the periodic
orbits of $F_{d,n}$ and $F_d$ coincide for every $n\ge t$. This definition
requires equality of the complete sequences of short cores, even when
different cycles have equal lengths. For each $n\ge n_1(d)$, the short
states on the cycle associated with $(C_1,\ldots,C_p)$ are therefore
$C_1[n],\ldots,C_p[n]$. Proposition~\ref{prop:length} gives
\eqref{eq:cycle-affine} for every such $n$, including any $n<U(d)$.

\begin{theorem}[Stabilization threshold]\label{thm:threshold}
We have $n_1(0)=1$. For every $d\ge1$,
\begin{equation}\label{eq:threshold}
 T_{d+1}\le n_1(d)\le U(d)\le T_{d+1}+2d-1-\lceil d/6\rceil .
\end{equation}
Consequently $n_1(d)=T_{d+1}+O(d)$ and
\begin{equation}\label{eq:limits}
 \lim_{d\to\infty}\frac{n_1(d)}{d^2}
 =\lim_{d\to\infty}\frac{\Em(d)}{d^2}=\frac12 .
\end{equation}
\end{theorem}
\begin{proof}
The upper bounds follow from Theorem~\ref{thm:main} and \eqref{eq:U},
which also give $n_1(0)=1$.
For $d\ge1$ put $N=T_{d+1}$. At $n=N$ the staircase
$(d+1,d,\ldots,1)$ is a fixed point. If $n_1(d)\le N-1$, the same
list of affine cycle lengths would apply at $N-1$ and $N$. One of them,
say $pn-b$, must satisfy $pN-b=1$. Its value at $N-1$ would then be
$1-p\le0$, impossible for a cycle. Dividing \eqref{eq:threshold} and
\eqref{eq:ex-bounds} by $d^2$ gives \eqref{eq:limits}.
\end{proof}

\begin{corollary}[Order of the error for even cutoffs]\label{cor:sharp}
For every even $d\ge4$,
\begin{equation}\label{eq:even-threshold}
 \frac d2+2\le n_1(d)-T_{d+1}\le2d-1-\lceil d/6\rceil .
\end{equation}
In particular, the error in $n_1(d)=T_{d+1}+O(d)$ cannot be reduced
to $o(d)$.
\end{corollary}
\begin{proof}
Put $d=2k$ and consider the two-cycle $(A,B)$ of \eqref{eq:even}
at $n=2(k+1)^2=T_{d+1}+d/2+1$. Only $A$ is short.
Thus $C=\core(A)$ is fixed by $F_{d,n}$.

Now pad $C$ so that the starting state has $2d$ piles. The short move
preserves $E$ since $c=d$ and $L=d+1$. It leaves $d+1$ nonsingletons,
including piles of sizes $2d$ and $d$. The first tall move selects at
least two piles and adds another nonsingleton. Until the first input
of maximum $d+2$, none of these nonsingletons can be lost. At that input
$m\ge d+2$, so Lemma~\ref{lem:tall} gives a strict loss of excess.
No later tall move recovers it. The returning core therefore differs
from $C$. By Lemma~\ref{lem:round} it is $F_d(C)$. This proves failure
of stabilization at $n$ and gives the lower bound. The upper bound
comes from Theorem~\ref{thm:threshold}.
\end{proof}

\begin{corollary}[The case $d=1$]\label{cor:one}
For $n\ge3$ the unique cycle consists of the hooks
$(k,1^{n-k})$ with $2\le k\le n-1$ and has length $n-2$.
Moreover $n_1(1)=3$.
\end{corollary}
\begin{proof}
For $d=1$ every small core has the form $(2^a)$ with $a\ge0$.
Its image under $F_1$ is $(2)$, the unique fixed core. The bounds in
\eqref{eq:threshold} coincide. From $(2,1^{n-2})$ the first move gives
$(n-1,1)$, and the largest pile decreases by one per move until the
short state returns. This also describes the fixed point at $n=3$.
\end{proof}

\begin{corollary}[The case $d=2$]\label{cor:two}
For $n\ge8$ there are exactly two cycles,
\begin{align*}
 Z_1&=\{(k,2,1^{n-k-2}):3\le k\le n-3\},\\
 Z_2&=\{(k,2,2,1^{n-k-4}):4\le k\le n-4\}\cup\{(3,3,1^{n-6})\},
\end{align*}
of lengths $n-5$ and $n-6$, respectively. Moreover $n_1(2)=8$.
\end{corollary}
\begin{proof}
For $C=(3^a,2^b)$ one has $\kappa(C)=(2^a)$. If $a=0$ the image is
$(3)$. If $a\ge1$, the exit starts at $(4,2^a)$ and its first move gives
$(3)\cup(a+1)$ after singletons are deleted. For $a=1,2$ this is already
small. For $a=3$ the next move takes $(4,3)$ to $(3,2,2)$. For $a\ge4$
the largest pile alone shrinks until the core is $(5,3)$, followed by
$(4,2,2)$ and then $(3,3)$. Thus the only periodic cores are the fixed
points $(3,2)$ and $(3,3)$. Theorem~\ref{thm:main} applies for $n\ge8$.

From $(3,2,1^{n-5})$ the first move gives $(n-3,2,1)$, and from
$(3,3,1^{n-6})$ it gives $(n-4,2,2)$. In both cases the largest pile
alone shrinks until its size is four, when the next move returns to the
initial short state. These are exactly the two displayed cycles.
At $n=7$ the state $(3,3,1)$ goes to the short state $(3,2,2)$, so the
fixed core $(3,3)$ fails to persist. This proves sharpness.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}[A finite calculation of the maximum excess]\label{cor:finiteex}
The maximum $\Em(d)$ is attained on a deck of size at most $U(d)$.
For $n\ge U(d)$ the maximum excess on the cycle corresponding to a
periodic orbit $\mathcal O$ of $F_d$ is
\begin{equation}\label{eq:peak}
 \max_{C\in\mathcal O}\max\{E(C),\,|C|-2\#C\}.
\end{equation}
\end{corollary}
\begin{proof}
Between consecutive short states the maximum excess occurs either at
the initial short state $\sigma=C[n]$ or immediately after it, since
every subsequent move up to the return is tall. For $n\ge U(d)$ the
proof of Theorem~\ref{thm:main} gives $\ell(\sigma)\ge2d\ge\sigma_1-1$.
By \eqref{eq:short} and \eqref{eq:smass},
\[
 E(\beta(\sigma))=E(C)+\sigma_1-1-\#C=s(C)-\#C=|C|-2\#C.
\]
Taking the maximum proves \eqref{eq:peak}. Its value is independent
of $n$, so testing all positive deck sizes through $U(d)$ suffices.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Threshold obstructions of periods three and five}
The three-cycle in the proof of Theorem~\ref{th:constant} also gives a lower bound for stabilization. A different
family provides a bound on cutoffs divisible by five, including those
coprime to six.
\begin{theorem}\label{th:families}
On the indicated progressions we have
\begin{align}
 n_1(d)&\ge T_{d+1}+d/3+3
 &&(3\mid d,\ d\ge6),\label{eq:three}\\
 \Em(d)&\ge T_{d-1}+2d/5+1
 &&(5\mid d,\ d\ge5),\label{eq:fiveE}\\
 n_1(d)&\ge T_{d+1}+2d/5+4
 &&(5\mid d,\ d\ge5).\label{eq:five}
\end{align}
\end{theorem}
\begin{proof}
First construct the five-cycle. Suppose $5\mid d$ and $d\ge5$.
Let $(q_1,\ldots,q_5)=(0,1,1,1,-1)$, extended periodically.
Take the state with $L=d+4$, $\ell=d$ and interior rows
\begin{equation}\label{eq:fiveP}
 P_t=d-t+q_t\qquad(1\le t\le d-1).
\end{equation}
In other words the followers of the largest pile are $P_t+1$.
The $P_t$ are weakly decreasing and positive. Since the sum of
the $q_t$ over these indices is $2d/5+1$, the starting excess is
$E_*=T_{d-1}+2d/5+1$ and the deck size is $T_{d+1}+2d/5+3$.

Successive inputs and inserted interior rows are given by
\begin{center}\normalfont
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Step & $r$ & $\ell$ & $m$ & $w$ & $E-E_*$\\
\midrule
1 &3& $d$   & $d-1$ & $d-2$ &0\\
2 &2& $d+1$ & $d+1$ & $d$   &0\\
3 &1& $d+2$ & $d+2$ & $d$   &0\\
4 &1& $d+3$ & $d+1$ & $d$   &$-1$\\
5 &0& $d+4$ & $d+4$ & $d-1$ &$-1$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the only row missed initially is the final two.
All positive rows are shaved thereafter. Before step three there
are exactly two ones, from the initial rows three and two.
Before step four there are exactly three ones, from the three
initial fours when $d\ge10$. For $d=5$ the two initial fours and
the first insertion give these three ones. Thus at the short
input $c=d-1$, with no pile of size two because no initial row
equals five and the first insertion has size $d-2$.
After step five the surviving original rows are the positive
$P_t-5$. The initially missed two has also disappeared.
The new rows are the positive terms of
$(d-1,d-1,d-2,d-3,d-6)$. This recovers \eqref{eq:fiveP}
since $P_{t+5}=P_t-5$ wherever defined. The length and maximum
also return. There is exactly one short state, proving least
period five and \eqref{eq:fiveE}.

For either family the unique short core $C$ is fixed by the actual
return map on that deck. By Lemma~\ref{lem:round}, padding $C$ to start with $2d$ piles computes $F_d(C)$.
In the three-cycle the short state has $c=d$ and one pile of size
two for $d\ge6$. Indeed the initial interior has exactly one three
and the new rows surviving to the short state have size at least
two. In the five-cycle $c=d-1$ and there are no twos.
Hence both padded short moves leave exactly $d$ nonsingletons,
including the new $2d$ and an old $d$. Their respective gains
are zero and one.

For the next three tall moves the thresholds are $d,d-1,d-2$.
Both large piles are selected throughout, and the selected count
is at most $d+2$ on these steps. Thus the maximum falls by one
and the nonsingleton count increases by one at each step.
There can be no loss of nonsingletons until the first input at
$r=1$. There the selected count is at least $d+3$, so
$\delta\ge2$. The returning excess is strictly lower in both
cases. Hence $F_d(C)\ne C$. Stabilization fails on the given
deck, proving \eqref{eq:three} and \eqref{eq:five}.
\end{proof}

At $d=5$ and $10$, \eqref{eq:five} gives $27$ and $74$, respectively,
which are the exact thresholds in Table~\ref{tab:summary}. It gives
$n_1(15)\ge146$. The three-cycle yields $n_1(9)\ge61$, again sharp.

\Needspace{8\baselineskip}
\subsection{Where the largest excess can occur}
\begin{lemma}\label{lem:near}
For all sufficiently large $d$, if a cycle has peak $E_0\ge T_{d-1}-d$, then on its deck
\begin{equation}\label{eq:deck}
 E_0+2d-O(\sqrt d)\le n\le E_0+2d+O(1)
\end{equation}
with absolute constants. In fact some short state has at most $d+O(1)$ piles.
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{sub:excess}. By the proof of Theorem~\ref{thm:excess},
$X\le2d$, $S\le N+2B\le2X$ and $D\le3X\le6d$.
If $z$ of the first $d$ terms $v_t$ vanish, then $T_z\le D$.
Hence $z=O(\sqrt d)$, and the interior at the peak has at least
$d-z$ parts. Since the preceding short input had $c_1$ nonsingletons,
we have $c_1\ge d-z$. The peak has length $c_1+1$ and maximum
at least $\ell_1\ge c_1$. This gives the lower bound.

For the other direction suppose along a sequence of cycles with $d\to\infty$ that
the minimum of $\ell-d$ on short inputs tends to infinity.
All short inputs then give tall images, and their lengths just after
the move are at most $d+3$ by Lemma~\ref{lem:count}.
The distances between consecutive short moves tend uniformly to
infinity, so their count $A$ in the window is $o(d)$.

We show that $G=o(d)$. A short gain $h=g_t>0$ with $2\le t\le d-1$
leaves at most $d+1-h$ piles. At least $h$ tall moves follow before
the next short state. They lie in the window, since age one is short.
At the $j$th of these moves, $1\le j\le h$, length is at most $d-h+j$
and the deficit is at least $\min(j,h+1-j)$, using $w\le\ell-1$
and $k_{t-j}\ge j$. Their sum is at least $h^2/4$.
These intervals are disjoint. Also $g_1\le z$ by the reserved-unit
argument. Thus $\sum_{t<d}g_t^2\le6D$ and $G^2\le6AD=o(d^2)$.
It follows that $B\le R\le G=o(d)$ and $D+S=X+2S\le2d+o(d)$.

Delete the oldest three positions. Every remaining position satisfies
$k_t\ge4$ and $r_t\le d-4$. The tall moves without loss form at
most $A+B+1$ consecutive strings. Along each string $w=m-1$, and
$m$ is nondecreasing because the selection threshold decreases by one.
Whenever $|w-d|<4$, the new pile is large enough to join the selected
piles at the next move, giving strict increase if the string continues.
Consequently at most seven positions per string have $|w-d|<4$.
All but $o(d)$ positions now contribute at least four to $D+S$,
a contradiction. Thus some short input has $\ell\le d+O(1)$.
At that input $L\le d+1$ and $n=E+L+\ell-1$, proving the claim.
\end{proof}

\begin{theorem}[The normalized threshold and excess]\label{th:link}
As $d\to\infty$,
\begin{equation}\label{eq:two}
 \Em(d)+2d-O(\sqrt d)\le n_1(d)\le\Em(d)+2d+O(1).
\end{equation}
In particular,
\begin{equation}\label{eq:link}
 \Delta_d:=\frac{n_1(d)-T_{d+1}}{d}
 =\frac{\Em(d)-T_{d-1}}{d}+O(d^{-1/2}).
\end{equation}
The normalized sequences have the same limit points, with
$\limsup_{d\to\infty}\Delta_d\le5/6$ and
$\liminf_{k\to\infty}\Delta_{2k}\ge1/2$.
\end{theorem}

\begin{proof}
Take $d$ sufficiently large. No stable core orbit can have a peak $\ge T_{d-1}-d$ on all large
decks, by Lemma~\ref{lem:near}. On a fixed stable orbit its peak is
constant for sufficiently large $n$ by Corollary~\ref{cor:finiteex}.
At any smaller $n$ on which the same core sequence occurs, its peak
cannot be larger. Indeed at each short core $C$ the two candidate
excesses are $E(C)$ and
$E(C)+\min(n-s(C),L-1)-\#C$, where $s(C)=|C|-\#C$.
All later moves up to the return are tall.
Since $\Em(d)\ge T_{d-1}$, any deck attaining it therefore lies
below $n_1(d)$ for large $d$. Apply the lower bound of \eqref{eq:deck}.

For the upper bound, a periodic core of $F_d$ has
$s(C)\le d+T_{d-1}-d=T_{d-1}$ for large $d$, by lifting to large decks.
Thus for $n\ge T_{d+1}=T_{d-1}+2d+1$ all these cores fit, since
$\#C\le d+2$, and $n-s(C)\ge2d$. Lemma~\ref{lem:round} preserves all their transitions.
If $n_1(d)>T_{d+1}$, the deck $n=n_1(d)-1$ must have an additional
cycle. It contains a short state with $\ell<2d$, for otherwise
the same lemma would identify its core orbit with one of $F_d$.
At this state $E\ge n-3d+1\ge T_{d-1}-d$.
Apply the upper bound of \eqref{eq:deck}. If $n_1(d)=T_{d+1}$,
the result follows at once from the staircase lower bound.
Subtracting $T_{d+1}$ proves \eqref{eq:link}, and the two limit bounds
follow from Theorem~\ref{thm:excess} and Corollary~\ref{cor:sharp}.
\end{proof}

\begin{corollary}\label{cor:odd}
The five-cycle constructed in Theorem~\ref{th:families} implies
$\limsup_{k\to\infty}\Delta_{2k+1}\ge2/5$.
If $\Em(d)-T_{d-1}=o(d)$ on any subsequence, then $\Delta_d$ does
not converge.
\end{corollary}
\begin{proof}
Take odd multiples of five in \eqref{eq:five}. For the second claim,
\eqref{eq:link} gives $\Delta_d\to0$ on the stated subsequence,
whereas the even lower bound in Theorem~\ref{th:link} excludes this.
\end{proof}

In particular, $\Em(2k)=2k^2$ for all $k$ would imply
$\Delta_{2k}\to1/2$. The converse at this precision yields
$\Em(2k)=2k^2+o(k)$.

For even cutoffs, \eqref{eq:even-threshold} and
Theorem~\ref{thm:excess} give the following intervals.
\begin{center}\normalfont
\begin{tabular}{@{}rrr@{}}
\toprule
$d$ & Interval for $n_1(d)$ & Interval for $\Em(d)$\\
\midrule
12 & $[99,112]$ & $[72,76]$\\
18 & $[201,222]$ & $[162,168]$\\
100 & $[5{,}203,5{,}333]$ & $[5{,}000,5{,}033]$\\
$1{,}000$ & $[502{,}003,503{,}333]$ & $[500{,}000,500{,}333]$\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{8\baselineskip}
\subsection{A single graph for the maximum excess}
One graph suffices for all deck sizes if each edge records the values
of $n$ for which it is used.
For $d\ge1$ take vertices $C\in\Bcal_d$ and the following labelled edges.
For each $N$ with $\max(1,\#C)\le N<2d$, give the edge from $C$ the
singleton label $\{s(C)+N\}$. Its endpoint is the first short core
from $(N)\cup\kappa(C)$, ignoring ones. Use one further edge
$C\to F_d(C)$ with the integer interval label
\[
 [\max(1,|C|,s(C)+2d),\infty).
\]
On this edge use $N=2d$ to evaluate the weight. On every edge put
\begin{equation}\label{eq:edge-weight}
 W(C,N)=E(C)+\bigl(\min(N,L-1)-\#C\bigr)_+,
 \qquad L=\max(\{1\}\cup C).
\end{equation}
Here $E(C)=s(C)-L+1$. The weight is the greater of the excesses just
before and just after the short move. The remaining moves to the return
are tall and cannot increase the excess.

\begin{proposition}\label{pr:weighted}
Take the maximum edge weight over the simple directed cycles whose
edge labels have nonempty common intersection. This maximum is exactly
$E_{\max}(d)$.
\end{proposition}
\begin{proof}
A recurrent orbit supplies such a cycle with $n$ in the intersection.
Conversely, choose any integer in a common intersection and pad every
vertex to that deck size. The edges are now the actual successive
returns. The maximum on a round is its edge weight, which proves both
inequalities.
\end{proof}
There are at most $2d$ edges per vertex. One can first examine cycles of
interval edges alone. For each remaining candidate edge, its singleton
label fixes the deck and forces each next edge. It suffices to follow
that path until it repeats or reaches a previously classified vertex
for the same label. For $1\le d\le7$ the combined search over both
types of edges reproduces the maxima in Table~\ref{tab:summary}.

\subsection{A reduction using diagonal hooks}
For $d\ge2$ the image of $F_d$ has largest part $d+1$, because the last
tall move leaves a largest old pile of that size. Restrict therefore to
$C\in\Bcal_d$ with $C_1=d+1$. Put $P_i=(C_i-2)_+$, dropping zeros and using $P_i=0$ beyond the last part. Write
$P'_i=\#\{j:P_j\ge i\}$, and let $k=\max\{i:P_i\ge i\}$. Its diagonal
hook lengths are
\begin{equation}\label{eq:diagonal-hooks}
 h_i=P_i+P'_i-2i+1,\qquad 1\le i\le k .
\end{equation}

\begin{theorem}[Reduction to diagonal hooks]\label{th:hook}
The value of $F_d(C)$ depends only on $(h_1,\ldots,h_k)$. In particular
the total number of periodic points is at most
\begin{equation}\label{eq:cnt}
 H_d=\sum_{k=1}^{d-1}
 \left[\binom{2d-k+1}{k}-\binom{d-2}{k}\right]
 =\Fib_{2d+2}-(d+1)-2^{d-2},
\end{equation}
where $\Fib_0=0,\ \Fib_1=1$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:round}, start at $(2d)\cup\kappa(C)$. As long as the largest part decreases
by one, the successive selection thresholds are $d,d-1,\ldots,2$.
At threshold $i+1$, exactly $P'_i$ of the original followers are selected. Each old pile joins when the threshold first reaches
its initial size and stays selected thereafter.

A pile born at threshold $b>i+1$ is selected at threshold $i+1$
exactly when its birth size was at least $i+1$. Indeed, the threshold
falls by one at each step. Such a birth has size at least $i+1$ exactly
when $b\le P_i+1$. At or below this bound the leader and at least $i$ old
piles contribute. Above the bound there are fewer than $i$ other old
piles and all still earlier births are too small, by induction.
Thus the birth size at $i+1$ is
\[
 m_{i+1}=1+P'_i+(P_i-i)_+
 =\begin{cases} h_i+i,&i\le k,\\
                1+P'_i\le i,&i>k.
   \end{cases}
\]
The descent is interrupted when $m_{i+1}>d+i$, equivalently when $i\le k$ and $h_i>d$.
Stop just after the first such move, or at the end of the descent
if none exists. The last threshold used is
$s=1+\max(1,\#\{i:h_i>d\})$.

The piles of size at least $s$ at that point are precisely
\begin{equation}\label{eq:hookbig}
 d+s-1,\qquad h_i+s-1\quad(s-1\le i\le k).
\end{equation}
The original followers have size at most $s-1$. A qualifying birth at
$i+1$ has been reduced another $i+1-s$ times. For $2\le j<s$, the
number of piles of size at least $j$ is
\begin{equation}\label{eq:hooksmall}
 1+P'_{j-1}+(P_{j-1}+2-s)=h_{j-1}+2j-s .
\end{equation}
Indeed, a birth at $b\ge s$ qualifies exactly when $b\le P_{j-1}+1$,
by the same induction, and $P_{j-1}\ge s-1$ in this range.
Equations \eqref{eq:hookbig} and \eqref{eq:hooksmall} determine the
whole remaining core. Continuing ordinary tall moves proves the
factorization.

The $h_i$ are positive, with gaps at least two. Also $k\le d-1$ and
$d+k-2\le h_1\le2d$, since $P_1=d-1$ and $k\le P'_1\le d+2$.
The number of $k$-element subsets of $[1,M]$ with gaps at least two is
$\binom{M-k+1}{k}$, by subtracting $0,1,\ldots,k-1$ in increasing
order. Subtracting those with $h_1<d+k-2$ gives \eqref{eq:cnt}.
The number of all subsets with gaps at least two in $[1,M]$ is
$\Fib_{M+2}$, by separating subsets according to whether they contain $M$.
For $M=2d$ remove the empty set and the $d+1$ lists of length $d$.
The lower cutoff on $h_1$ removes a further $2^{d-2}-1$ lists. Finally $F_d$ is injective
on its periodic points, so distinct periodic points have distinct
hook lists.
\end{proof}

This reduction preserves every cycle period. Write
$F_d=G\circ h$ with $h$ the hook list and $G$ the construction above.
A cycle of $h\circ G$ lifts via $G$, and the reverse correspondence
via $h$ is inverse up to rotation. Every enumerated list is realizable.
Put $q_i=h_i-2(k-i)-1$, $a_i=\min(q_i,d-1-k)$ and $b_i=q_i-a_i$.
These are nonnegative weakly decreasing sequences. Use arms $k-i+a_i$
and legs $k-i+b_i$ at diagonal position $i$ of a Ferrers diagram.
This gives width $d-1$ and height at most $d+2$. Adding two to every
positive row recovers an admissible $C$.

\subsection{A family with arbitrarily long initial paths}
\begin{proposition}\label{pr:template}
Let $Q_d=(d+1,d+1)$. For every fixed $J$, the first $J+1$ terms
$F_d^j(Q_d)$, $0\le j\le J$, are distinct for all sufficiently
large $d$. Consequently, if $Q_d$ is recurrent for infinitely many
$d$, then the least periods of the core maps are unbounded.
\end{proposition}
\begin{proof}
Consider a family with $g$ parts $d+a_i$, where the fixed integers
$a_i$ may be negative and $\max_i a_i=1$, and a fixed list of bounded parts. We show that its
image has the same form with $g+1$ in place of $g$.

In the initial descent from $2d$, the $g$ large followers all enter
within a bounded number of steps. Choose a fixed threshold $B$
larger than $g+1$ and all bounded initial followers. Until the selection threshold
falls to $B$ the only possible births have size at most $g+1$.
After all $g$ followers join, every such birth has size exactly $g+1$.
When the selection threshold reaches $B$, only the leading pile still has size
$d$ plus a constant. There are $d$ plus a constant copies of $g+1$,
and all remaining parts and multiplicities are fixed.

More generally, suppose a group of $d$ plus a constant copies of size
$j\ge2$ awaits selection, with the total number of other nonsingletons bounded independently of $d$.
We ignore singletons throughout the descent.
Until the selection threshold reaches $j$, the group remains unchanged. Only a
bounded number of moves is needed because the maximum is $d$ plus a
constant and the other births have bounded size. At threshold $j$ the
group is shaved and produces exactly one new pile of size $d$ plus a
constant. The group now has size $j-1$ per pile, and all previously
large piles remain large. Apply this successively at $g+1,g,\ldots,2$.
The group then disappears into singletons. The leader and the $g$
new large piles give $g+1$ large parts. The final descent takes
boundedly many moves and adds no large pile. The number of piles outside the group stays bounded, since only
boundedly many moves intervene between successive shavings of the
group. All comparisons in these
bounded portions stabilize for sufficiently large $d$ because they
compare constants or integers of the form $d+a$. Hence the remaining
bounded list is eventually fixed. This proves the assertion.
Starting with $g=2$ gives $j+2$ parts larger than $d/2$ at iterate $j$
for fixed $j$ and large $d$, proving distinctness.
\end{proof}

\Needspace{8\baselineskip}
\section{Core orbits and time to recurrence}\label{sec:computation}
The separate verification supplement contains the programs and
instructions for reproducing the computations in this section.

\subsection{Classification through \texorpdfstring{$d=11$}{d = 11}}

\begin{theorem}[Computer-assisted classification]\label{thm:computed}
For $0\le d\le11$, Table~\ref{tab:summary} gives all eventual cycle
lengths with multiplicity, the least threshold $n_1(d)$ and the maximum
excess over all deck sizes. For $d\ge1$ in this range the correspondence
fails at $n_1(d)-1$. Define
\[
 S=\Bcal_d\cap\big\{\varnothing,(3^4),(5^2),(6,5),
 (9,7^2),(d+1,8^2,3),(d+1,8^2,3^3)\big\}.
\]
The set of all periodic points of $F_d$ is
$F_d^{12}(S)\cup F_d^{13}(S)\cup F_d^{14}(S)$, with cyclic order
given by $F_d$.
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Eventual cycle lengths and sharp thresholds. The column $z_-$
counts cycles at $n_1(d)-1$ when this is a positive deck size.
The column $n_E$ gives the smallest deck attaining $\Em(d)$.}
\label{tab:summary}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrlrrrr@{}}
\toprule
$d$ & $|\Bcal_d|$ & Eventual cycle lengths & $n_1(d)$ & $z_-$ & $\Em(d)$ & $n_E$\\
\midrule
0 & $1$           & $n$                                  & 1  & n/a & 0  & 1\\
1 & $4$           & $n-2$                                & 3  & 1 & 0  & 1\\
2 & $15$          & $n-5,\ n-6$                         & 8  & 1 & 2  & 8\\
3 & $56$          & $n-10$                               & 13 & 1 & 4  & 12\\
4 & $210$         & $n-12$                               & 19 & 2 & 8  & 18\\
5 & $792$         & $n-16$                               & 27 & 2 & 13 & 26\\
6 & $3{,}003$     & $2n-39$                              & 33 & 3 & 18 & 32\\
7 & $11{,}440$    & $n-23,\ n-24,\ n-24,\ n-25$        & 39 & 6 & 21 & 34\\
8 & $43{,}758$    & $n-28,\ n-29$                       & 51 & 3 & 32 & 50\\
9 & $167{,}960$   & $n-34$                               & 61 & 2 & 39 & 60\\
10 & $646{,}646$  & $n-36,\ n-37,\ n-40,\ 2n-76,\ 2n-78$ & 74 & 6 & 50 & 72\\
11 & $2{,}496{,}144$ & $n-42,\ 3n-129,\ 3n-132$          & 80 & 4 & 55 & 76\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proof}[Exhaustive verification]
Starting with $\varnothing$, append parts from $2$ to the preceding
part (initially $d+1$), stopping at $d+2$ parts. This lists each core
once and gives the count in \eqref{eq:cardinality}. From each unvisited
core follow \eqref{eq:map} to the first visited vertex. If it belongs
to the current path, its terminal segment is a new cycle. Rotate each
cycle to put the lexicographically least core first.

The union of these cycles agrees with the three images of $S$ above.
Direct iteration from $S$ takes at most twelve steps to reach a cycle
and gives periods at most three. Formula~\eqref{eq:cycle-affine} gives
the lengths. For instance, at $d=6$ the cores $(7,5,4,2,2)$ and
$(7,6,3,3)$ give $2n-39$. At $d=7$ the distinct fixed cores
$(8,6,4,4,2)$ and $(8,6,5,3,2)$ both give $n-24$.

Repeat the search on $\Bcal_d(n)$ for $1\le n\le U(d)$. For
$N=n-s(C)\ge2d$ use Lemma~\ref{lem:round}. Otherwise form
\eqref{eq:beta-core}, delete ones (including the new pile if $N=1$)
and apply $\hd$ until the core is small, allowing an immediate return.
Lemma~\ref{lem:count} ensures completeness. Compare the ordered cycles
up to rotation. Counts alone would miss the discrepancy at $d=3$,
where there is one cycle both at $n=12$ and for all $n\ge13$.
By Theorem~\ref{thm:main}, $n_1(d)$ is one plus the last discrepant
deck size, or one if none occurs.

Finally expand each recurrent round by Definition~\ref{def:game},
retaining the singleton count. Check mass, the next short core and
the total period against \eqref{eq:length}. Recording the greatest
excess and its first deck gives the last two columns by
Corollary~\ref{cor:finiteex}.
\end{proof}

\subsection{Orbit counts from diagonal hooks}\label{sub:counts}

\begin{proposition}[Computer-assisted orbit counts]\label{pr:counts}
The periodic orbits of $F_d$ for $12\le d\le18$ have the following
counts. The five central columns give the numbers of orbits of each
least period. No other periods occur in this range.
\begin{center}\normalfont
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$d$ & $H_d$ & 1 & 2 & 3 & 4 & 11 & Orbits & Points\\
\midrule
12 & $120{,}356$ &2&1&0&0&0&3&4\\
13 & $315{,}749$ &4&0&0&0&0&4&4\\
14 & $827{,}929$ &6&1&4&0&0&11&20\\
15 & $2{,}170{,}101$ &1&0&1&0&0&2&4\\
16 & $5{,}686{,}486$ &7&1&0&1&0&9&13\\
17 & $14{,}897{,}566$ &2&1&1&0&0&4&7\\
18 & $39{,}022{,}614$ &9&9&0&1&1&20&42\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}[Exhaustive verification]
Enumerate the gap-two lists in \eqref{eq:cnt}. Follow $h\circ G$
from each unvisited list, recording the current path. A return to a
list on the path closes exactly one new orbit. A return to a previously
completed path adds none. Check each cycle by applying the ordinary
pile rule to its lifted cores. The list count agrees with $H_d$ in
\eqref{eq:cnt}.
\end{proof}

\subsection{Longer periods}
Let $P(d)$ be the least eventual period of the orbit of $\varnothing$
under $F_d$. This is a statistic of a single orbit.

\begin{proposition}[Period records, computer-assisted]\label{prop:long}
Starting with $P(0)=1$, the strict records of $P(d)$ through $d=133$
are given below, read down each block. Here $\mu$ is the transient
length, $p=P(d)$ and $b$ is the total core size over one period.
\begin{center}\small\normalfont
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{6mm}}rrrr@{\hspace{6mm}}rrrr@{}}
\toprule
$d$&$\mu$&$p$&$b$&$d$&$\mu$&$p$&$b$&$d$&$\mu$&$p$&$b$\\
\cmidrule{1-4}\cmidrule{5-8}\cmidrule{9-12}
6&9&2&39&40&32&105&33,068&66&61&279&198,502\\
11&12&3&132&52&142&185&90,126&70&226&348&270,874\\
22&45&29&3,809&53&41&191&95,226&85&208&719&766,982\\
33&36&87&20,574&59&56&202&119,919&133&421&1,062&2,471,598\\
\bottomrule
\end{tabular*}
\end{center}
In particular, at $d=133$ there is a cycle of length
$1{,}062n-2{,}471{,}598$ for every $n\ge U(133)$.
\end{proposition}
\begin{proof}[Verification]
For each $0\le d\le133$ iterate $C_j=F_d^j(\varnothing)$ until the
first repetition $C_r=C_i$, $i<r$. The earlier cores are distinct,
so $\mu=i$, $p=r-i$ and $b=\sum_{j=i}^{r-1}|C_j|$. Retain each
$p$ exceeding all previous periods. Independently, at every step
the first return from $C_j[|C_j|+2d+1]$ gives $C_{j+1}$ after deletion
of singletons, as in Lemma~\ref{lem:round}. Apply Theorem~\ref{thm:main}.
\end{proof}

\begin{proposition}[First-return certificates]\label{pr:records}
The following are the least periods for the two-pile seed $Q_d=(d+1,d+1)$ and the corresponding offsets
in \eqref{eq:cycle-affine}.
\begin{center}\normalfont
\begin{tabular}{@{}rrr@{}}
\toprule
$d$& Least period $p$ & $\sum_{i=1}^p|C_i|$\\
\midrule
$50{,}000$ & $14{,}343$ & $2{,}789{,}637{,}465{,}880$\\
$100{,}000$ & $28{,}721$ & $22{,}314{,}266{,}644{,}054$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}[Computational verification]
Iterate \eqref{eq:map} from $Q_d$, comparing the full vector of
multiplicities with the initial vector after each return. The first
equality occurs at the indicated $p$. Sum the core sizes before that
return, including $Q_d$. To accelerate tall moves, measure selected
sizes relative to the threshold and leave other sizes absolute.
A unit drop preserves the relative sizes of shaved piles. When a new
pile takes the lead, shift the threshold and reclassify the piles that
cross it. Skip descents of a lone leader only up to the next possible
interaction. Direct pile moves on the orbits of $\varnothing$ and
$Q_d$ for $1\le d\le133$ agree on all $73{,}054$ tested transitions.
\end{proof}

The first-return examples give finite lower bounds on the periods.
Proposition~\ref{pr:template} shows how recurrence of the seed for
infinitely many cutoffs would give unbounded periods.

\Needspace{8\baselineskip}
\subsection{A binary rotation on twenty coordinates}
\begin{theorem}\label{th:bits}
The map $F_{226}$ has at least $1{,}048{,}576$ periodic points
and at least $52{,}488$ distinct periodic orbits.
\end{theorem}
\begin{proof}
For $d=226$ use the following core $A$, with entries read by rows.
\begin{center}\small
$\begin{array}{rrrrrrrrrr}
227&187&184&182&179&176&173&170&168&164\\
162&158&156&153&149&147&143&134&119&115\\
112&106&101&95&90&86&82&80&79&75\\
70&65&65&62&60&59&58&54&53&50\\
49&46&44&41&39&35&33&31&29&28\\
23&22&19&17&14&12&10&6&5&
\end{array}$
\end{center}
Use one-based row indices in the cyclic order
\[
 I=(7,41,14,56,50,24,57,45,22,48,8,43,32,29,15,58,36,39,25,44).
\]
Let $\rho$ take each index to the next, wrapping at the end.
For $S\subseteq I$ let $A_S$ increase each row in $S$ by one.
For each $i\in I$ we have $A_{i-1}>A_i$, so all choices give
distinct partitions in the required order.

It suffices to check 22 returns. For $S=\varnothing,I$ and each
singleton $\{i\}$, start at $(2d)\cup\{x-1:x\in A_S\}$ and apply
the tall move of Lemma~\ref{lem:tall}. If $t_j$ is the threshold
before move $j$ and $m_j$ piles are selected, set
\[
 t_1=226,\qquad t_{j+1}=t_j-1+\delta_j,\qquad
 \delta_j=\max(0,m_j-d-t_j+1).
\]
For all 22 inputs the only nonzero corrections are
$(\delta_{222},\delta_{228},\delta_{244},\delta_{280})=(5,15,35,112)$,
at thresholds $5,4,3,2$, respectively. The first short state occurs
at $t_{393}=1$. After deletion of singletons, the two endpoints
return to themselves and $A_{\{i\}}$ returns to $A_{\{\rho(i)\}}$.

To extend the check to every subset, keep the singletons during the
descent. With fixed threshold $t$, the update $x\mapsto x-\ind_{x\ge t}$
is nondecreasing, as is the number selected. Sorting therefore
preserves coordinatewise order. The endpoint trajectories have the
same maximum at each input. Induction places every intermediate
trajectory between them with that same threshold at every step.
Each descent starts with $60$ piles since $A$ has $59$ parts and $\min A=5$.
After $392$ tall moves there are $452$ piles. Both endpoint outputs
have $59$ nonsingletons, so every intermediate output does too.
Removing the $393$ singletons leaves
$|F_d(A_S)|=2d+|A|+|S|-59-393=|A|+|S|$.

For $S\ne\varnothing$, order preservation gives, in each row $j$,
\[
 (F_d(A_S))_j\ge \max_{i\in S}(F_d(A_{\{i\}}))_j
 =\max_{i\in S}(A_{\{\rho(i)\}})_j=(A_{\rho(S)})_j .
\]
The two partitions have equal mass, so equality holds in every row.
The empty set was checked directly.

This is binary rotation on 20 positions. Counting fixed words for
each rotation gives
\[
 2^{20}=1{,}048{,}576\quad\text{points},\qquad
 \frac1{20}\sum_{j=0}^{19}2^{\gcd(20,j)}
 =52{,}488\quad\text{orbits}.
\]
\end{proof}
Since $|A|=5{,}251$, every such word of weight $w$ and least period $p$
gives a cycle of length $p(n-5{,}251-w)$ for $n\ge26{,}291$ by
Theorem~\ref{thm:main}. The family has periods dividing 20.
The larger period $28{,}721$ certified in Proposition~\ref{pr:records}
concerns another cutoff. Neither finite example proves unboundedness.

\Needspace{8\baselineskip}
\subsection{The maximum time to recurrence}\label{sub:time}
Write $M_d(n)$ for the maximum, over initial partitions of $n$, of the
first time at which the current state lies on a cycle. The relevant
time can be strictly earlier than the first recurrent short state.

\begin{theorem}\label{th:time}
For every fixed $d\ge1$ there are an effectively computable integer
$A_d\ge1$ and an integer-valued periodic function $b_d$ such that
\begin{equation}\label{eq:time}
 M_d(n)=A_dn+b_d(n)\quad\text{for all sufficiently large }n,
 \qquad b_d(n+L_d)=b_d(n),\quad L_d=\lcm(1,\ldots,2d).
\end{equation}
The period displayed here is an upper bound on the least period.
The first two positive cutoffs satisfy the following exact formulas for every $n$.
\begin{align}
 M_1(n)&=\begin{cases}0&n\le2,\\\max(2,n-3)&n\ge3,\end{cases}
 &
 M_2(n)&=\begin{cases}0&n\le2,\\2&n=3,4,\\3&n=5,\\n&n\ge6.\end{cases}
 \label{eq:small}
\end{align}
\end{theorem}

\subsubsection{The two small cutoffs}
For $d=1$ and $n\ge3$ the recurrent states are the hooks with largest
part between $2$ and $n-1$ (Corollary~\ref{cor:one}). The all-ones
state enters after two moves. A tall nonhook cannot become a hook in
one move. If two or more piles are selected, both the new pile and a
shortened maximum are nonsingletons. Otherwise another nonsingleton
survives. The first short state from a nonhook is therefore
$(2^a,1^{n-2a})$ with $a\ge2$. It takes $n-a-\ell$ tall moves to
reach it from a state with $\ell$ piles, followed by one move to a
recurrent hook. This gives at most $n-3$. For $(n-2,2)$ the first short
state has $a=2$. When $n=4$ this is the initial state, and for $n\ge5$
the last tall input has core $(3,2)$. Thus the bound is attained. The cases $n\le2$ follow directly.

For $d=2$ and $n\ge8$ the two cycles have the following cores
(Corollary~\ref{cor:two}).
\[
 (k,2),\quad 3\le k\le n-3,\qquad
 (k,2,2),\quad4\le k\le n-4,\qquad (3,3).
\]
At a short start $(3^a,2^b,1^u)$ put $N=n-2a-b$.
If $a=0$, the first move creates $(N)$ after dropping ones, and it
takes $N-3$ more moves to reach $(3)$. Two more give $(n-2,2)$ and
$(n-3,2)$. This takes exactly $N$ moves and attains $n$ from all ones.
For $a=1,2$ the core $(N,2^a)$ reached in one move is recurrent or
enters in one further move. This includes $a=2,N=3$.
For $a=3,N\ge4$, it takes $N-3$ moves to reach $(4,2^3)$,
followed by $(4,3)$, $(3,2,2)$ and a recurrent state. If $a=N=3$,
two moves suffice. For $a\ge4$, the core $(4,2^a)$ is followed by
$(a+1,3)$, a descent to $(5,3)$ and a step to $(4,2,2)$. This takes
at most $N+a-5$ moves in total.

From a tall start the first short state has $a\ge1$ and is reached
in at most $n-3$ moves. If $a\ge3$, its tall predecessor had maximum
four and exactly three nonsingletons, at least two of size four.
The only possibilities are $(4,4,2),(4,4,3),(4,4,4)$, ignoring ones.
Of these only the first has a tall predecessor, namely $(5,5)$, and
that has none. A predecessor of maximum four leaves no old pile
larger than three and so cannot produce two fours. With previous
maximum five, the cutoff is three. To leave two fours one must shave
at least two piles. A core of length three then forces exactly two
old piles, both of size five, and the new pile has size two.
A predecessor of $(5,5)$ would have to leave one five and create
another. Its maximum would be six and all five selected piles would
survive, which is impossible. Thus at most two tall moves
precede a short state with $a\ge3$, giving the required bound.
For $n=1,\ldots,7$ tracing the orbits of all partitions gives maxima
$0,0,2,2,3,6,7$.

\subsubsection{Reduction to the first short core}\label{sub:shorttime}
Now fix $d\ge2$. We prove \eqref{eq:time} and give a finite procedure
for its coefficients. Throughout the proof $n$ may be taken sufficiently
large in terms of $d$. In particular take $n>(d+1)^2$, so the image of
every short start is tall. For an initial tall state use its first short
core $C$. For an initial short state use the next short core $C$.
In either case $C\in\Bcal_d$ and $C_1=d+1$. The time to this visit is
\begin{equation}\label{eq:visit}
 n-s(C)-e,\qquad
 e=\begin{cases}
 \ell(\lambda)&\lambda\text{ tall},\\
 c(\lambda)&\lambda\text{ short}.
 \end{cases}
\end{equation}
This follows by counting piles. Write $D_C(n)$ for the time to
recurrence from $C[n]$. If $C$ is nonperiodic under $F_d$, the exact
entry time from $\lambda$ is
\begin{equation}\label{eq:score}
 n-s(C)-e+D_C(n).
\end{equation}
Earlier entry would force $C[n]$ to be recurrent. Periodic $C$ gives
at most $n-d$ moves and can be ignored in maximizing. Indeed all ones
take $n-d$ moves to reach the nonperiodic core $(d+1)$. Every periodic
core contains $d+1$ and hence gives a nonempty $\kappa$. A tall core
with at least two parts retains at least two through the exit. If only
one pile is shaved, the others remain, and otherwise the new pile and
the shortened leader both survive.
Thus $(d+1)$ cannot lie on a core cycle.

\begin{lemma}\label{lem:entry}
For each $C\in\Bcal_d$, $D_C(n)$ is eventually an affine function of $n$
with nonnegative integer slope.
\end{lemma}
\begin{proof}
Choose $B=2d+(d-1)(d+2)$ and take $n$ large enough that
$n-s(C)>B$ for all $C\in\Bcal_d$ and that stabilization holds. In each
round the part of the path above height $B$ consists exactly of
$(H)\cup\kappa(C)$ with $B<H\le n-s(C)$ in decreasing order.
Indeed, only the leader is shaved on the descent to $2d$. At $2d$ the value of $s$
is at most $B-1$ and each subsequent tall move decreases $s$ by one.
The path starting at height $B$ and ending at the next short core is
therefore fixed, with no later height above $B$ during that round.

For periodic $C$, $D_C=0$. Otherwise suppose $\kappa(C)=\kappa(P)$
for a periodic core $P$. Such a $P$ is unique since $\kappa$ determines
$F_d$ and $F_d$ permutes the periodic cores. The first recurrent state
occurs on the upper descent after $1+\max(0,s(P)-s(C))$ moves.
If there is no match, it takes $1+n-s(C)-B$ moves to reach height
$B$. Compare the remaining fixed path with all periodic paths at
heights at most $B$. A match adds a constant. With no match, add the
fixed time to the next short state and then $D_{F_d(C)}(n)$.
Iteration terminates at a periodic core or an earlier match, proving
the lemma.
\end{proof}

\subsubsection{Bounding the number of initial piles that matter}\label{sub:bounded}
Let $K=2d$. Call a tall core $Y$ \emph{extendible} if $Y_1-Y_2\ge d$,
using $Y_2=1$ for a one-part core. Increasing the first pile arbitrarily
preserves the first short core. Each added card is shaved alone before
the original core is reached. In particular an extendible $Y$ of mass
at most $n$ can be realized with $n$ cards and no singletons, at cost
$e=\#Y$ in \eqref{eq:visit}.

Consider the tall portion before the designated short visit. If any
extendible core occurs, the last one has at most $K$ parts.
Otherwise, starting there with more than $K$ nonsingletons, their
number could not decrease until the next input of maximum $d+2$.
Such an input must occur before the short visit. At that point all
$m\ge2d+1$ nonsingletons are selected, creating a new leader of size
$m$ with all followers of size at most $d+1$. This gives a later
extendible core, a contradiction. By the same argument an initial
tall core with more than $K$ parts always leads to an extendible core.
Consequently it suffices to consider $e\le K$ whenever an
extendible core occurs. If the given start has higher cost, extending
the last such core gives the same $C$ at cost at most $K$, which
increases \eqref{eq:score}.

If no extendible core occurs, the first tall core has bounded mass.
Indeed its count is at most $K$ and also stays at most $K$ until the
first maximum $d+2$. Before this maximum, each move selects at least
two piles and adds one nonsingleton, so at most $K$ moves are needed.
At maximum $d+2$ the value of $s$ is at most $K(d+1)$, and it has
decreased by one at each tall step. Thus the initial tall core has
mass at most $K(d+3)$. Such a core cannot be the image of a short start
once $n>(d+1)K(d+3)$, since that image contains a pile of size at
least $n/(d+1)$. As a tall start with arbitrary padding it contributes
a fixed time to the short visit and then $D_C(n)$.

It remains to handle starts of cost $e\le K$. Short starts of this
kind have one of finitely many cores, and for large $n$ their target is
given by $F_d$. For tall starts the next lemma identifies precisely
which targets are available at each cost.

\subsubsection{The dependence on the residue class}
\begin{lemma}\label{lem:cap}
For fixed $d$ and $K$, among tall starts with at most $K$ piles,
the set of pairs $(e,C)$ attainable at deck size $n$ is eventually
periodic in $n$, with a period dividing $\lcm(1,\ldots,K)$.
\end{lemma}
\begin{proof}
Write the nonsingletons as $x_1\ge\cdots\ge x_c\ge2$ and the number of
ones as $u=e-c$. Fix $c,u$. Take $B=(d+1)\max(K,d+1)$ and $H=B+d$, and assume
$x_1\ge H$, as holds for large $n$. While the maximum exceeds $H$,
only original piles can be selected, since births have size at most
$K$. The maximum drops by one each time and an original pile once
selected stays selected. Define
\begin{equation}\label{eq:birth-counts}
 T=x_1-H,\quad t_i=\min(T,(x_i-B)_+),\quad b_i=x_i-t_i,\quad
 q_i=t_i-t_{i+1},\qquad t_{c+1}=0 .
\end{equation}
At height $H$ the original piles have sizes $b_i$ and there are $q_i$
births of size $i$. This is because $t_i$ counts exactly the steps on
which pile $i$ is selected. In particular $b_1=H$.
Conversely, for any resulting nonincreasing list $b$ with $b_1=H$
and $b_c\ge2$, the allowed $q_i$ are arbitrary nonnegative integers
supported on
\begin{equation}\label{eq:support}
 \#\{j:b_j>B\}\ \le i\le\ \#\{j:b_j\ge B\}.
\end{equation}
Indeed $t_i=T$ above $B$, $t_i=0$ below $B$, and at $B$ arbitrary
intermediate values are possible in nonincreasing order.
Reconstruct $x_i=b_i+\sum_{j\ge i}q_j$. In particular
\begin{equation}\label{eq:coin}
 n=u+\sum_i b_i+\sum_i i q_i .
\end{equation}

We show that the first short core depends on the $q_i$ only through
$\min(q_i,J)$, where $J=H+d+1$. To bound the number of piles that can
be selected high in the diagram, consider the potential
\begin{equation}\label{eq:potential}
 V(\lambda)=\sum_i\min\{d+1,(\lambda_i-B)_+\}.
\end{equation}
Initially $V\le K(d+1)\le B$. We check that $V\le B$ throughout
the ordinary tall trajectory. If $L>H$, only piles above $B$ are
selected, so $m\le V\le B$. The new pile adds zero to $V$.
When $L\le H$, all $p$ piles above $B$ are selected and each loses
one unit of potential. If $p\ge d+1$ this offsets the contribution of
the new pile. If $p\le d$, the new potential is at most
$p(d-1)+d+1\le d^2+1\le B$. This proves the bound.

Starting from height $H$, record the multiplicities of sizes $2$ through
$H+d$ with every count truncated at $J$. If a move creates $m\ge J$,
then $L\le H$ by the potential bound. Every old survivor has size at
most $H-1$. Thus the new leader alone is shaved until its height
reaches $H+d$. Replace the birth and this descent by a single step
inserting $H+d$. All other births have size at most $H+d$ already.
The recorded states now form a subsequence of the ordinary trajectory
after ones are deleted.

The truncated counts determine the maximum, the selection threshold
and $\min(m,J)$. They also determine the next truncated counts, since
an entire size class moves together and counts combine by addition.
In particular $\min(J,a+b)=\min(J,\min(J,a)+\min(J,b))$.
Every reachable truncated path terminates because a finite realization
reaches a short state. Its output is exact by Lemma~\ref{lem:count},
since $d+2<J$. This proves the asserted finite reduction.

Fix the parameter vector $(\min(q_i,J))_{i=1}^c$, including its first
coordinate. Singleton births do not affect the tall moves, but $q_1$
contributes to \eqref{eq:coin}. When allowed by \eqref{eq:support}, it
is unrestricted and yields a step of size one upon saturation.
If no coordinate is saturated, the vector gives only one deck size.
Otherwise \eqref{eq:coin} gives a fixed integer
plus all nonnegative combinations of the saturated indices in
\eqref{eq:support}. For any one such index $i$, each attainable residue
modulo $i$ occurs at every value above its first occurrence in that
residue. These first occurrences are obtained by shortest paths on
the residues, with a step of size $j$ and cost $j$ for each allowed
generator $j$. Taking the union over the finitely many choices proves
the assertion, including effectiveness.
\end{proof}

\subsubsection{Recovering the maximum}
For each bounded tall core with no extendible core on its way to a nonperiodic $C$, \eqref{eq:score} gives
an affine function with slope that of $D_C$. For each candidate of
cost $e\le K$ it gives an affine function with slope one greater than
that of $D_C$, available on the residue classes just computed.
The largest slope is present on \emph{every} residue class. Indeed,
a bounded-mass family with arbitrary padding is always present, and
so is a bounded-cost short start with its fixed core. A bounded-cost
tall start on arbitrarily large decks must encounter an extendible
core, since otherwise its mass including its bounded number of ones
would be bounded. Extend that core on every sufficiently large deck.
The resulting start has the same target and slope. The all-ones start
ensures a slope at least one.

Taking the largest intercept of that slope on each residue class now
proves \eqref{eq:time}. The thresholds involved are effective, since
the last comparisons are intersections of finitely many affine
functions. For smaller $n$ an exact recursion uses the same core
description. Mark the recurrent cores by expanding the rounds of
the periodic orbits of $F_{d,n}$. Give them distance zero. On every
other core $X$ of mass at most $n$, assign distance one plus the
distance of $\core(\tau_d(X[n]))$, storing each computed distance.
The remaining graph has no directed cycle. The largest distance is
$M_d(n)$. This completes the proof of Theorem~\ref{th:time}.
\hfill$\square$

\Needspace{8\baselineskip}

\subsection{A finite formula for the slope}\label{sub:slope}
Fix $d\ge2$ and let $\mathcal P_d$ be the set of periodic
points of $F_d$. Define
\begin{equation}\label{eq:h}
 h(C)=\min\{j\ge0:\kappa(F_d^j(C))\in\kappa(\mathcal P_d)\}.
\end{equation}
This is the eventual slope of $D_C(n)$, by the matching argument in
Lemma~\ref{lem:entry}. In detail, equality of the follower lists
gives a meeting in bounded time on the descent of the new leader.
Without such a match the round takes $n+O_d(1)$ steps before reaching
the bounded part of the descent. A meeting there implies the next
short core is periodic. This gives \eqref{eq:h} by iteration.

Recall that extending the first pile of an extendible core adds
moves during which only that pile is shaved.
Define $\mathcal Y_d$ to consist of $(d+2)$ and the following cores.
\begin{equation}\label{eq:y}
 (d+p)\cup W,\quad 2\le p\le d+1,\quad
 2\le W_i\le p,\quad \#\{i:W_i=p\}\ge p-1,\quad
 1+\#W\le 2d+2-p.
\end{equation}

\begin{theorem}[Slope of the maximum entry time]\label{th:slope}
With $\Fib_0=0$, $\Fib_1=1$ and the usual Fibonacci recurrence,
the slope from Theorem~\ref{th:time} satisfies
\begin{equation}\label{eq:slope}
 A_d=1+\max_{Y\in\mathcal Y_d}h(\Omega_d(Y)),\qquad
 |\mathcal Y_d|=\Fib_{2d+1}.
\end{equation}
\end{theorem}
\begin{proof}
Consider the last extendible core on a tall path to its first short
core. A one-part core must then be $(d+2)$. With two or more parts
the gap is exactly $d$, since a larger gap gives another extendible
core at the next step. Write the core as $(d+p)\cup W$ with $p=\max W$.
If $p>2$ and the first selected count is below $p$, the shortened
leader has a gap of at least $d$ again. Thus $W$ contains at least
$p-1$ copies of $p$, also true at $p=2$.

Until the first maximum $d+2$, every input with larger maximum
selects at least two piles and adds a nonsingleton. This follows
from the initial tie at the threshold and the absence of any later
extendible core. At least $p-2$ such steps are needed. At maximum
$d+2$ there are at most $2d$ nonsingletons, since otherwise shaving
all of them gives a new leader of size at least $2d+1$ with followers
at most $d+1$. This proves the bound on $\#W$ in \eqref{eq:y},
which combined with the multiplicity requirement implies $p\le d+1$.

Every listed $Y$ is extendible and realizes $C=\Omega_d(Y)$ in
$n-s(C)-\#Y$ steps on every sufficiently large deck by extension.
If $C$ is nonperiodic, entry cannot occur earlier, so the total
slope is $1+h(C)$. The choice $(d+2)$ gives the nonperiodic core
$(d+1)$, ensuring a lower bound of at least one even if the maximum
in \eqref{eq:slope} vanishes.

For the upper bound designate the first short visit after at least
one move. The time to this visit is at most $n$ by the pile count.
If there is an extendible tall core along the way, its last occurrence
provides a member of $\mathcal Y_d$. If there is none, the initial
tall core has bounded mass by Section~\ref{sub:bounded}, so the
initial segment has bounded length. For large $n$ such a path cannot
start with a short move, which creates a pile of size at least
$n/(d+1)$. Its total slope is at most $h(C)$.
Now $h(C)\le1+h(F_d(C))$, and $F_d(C)$ is reached by a tall path
starting from the extendible core $(2d)\cup\kappa(C)$. Thus this
case also satisfies the bound. There are only finitely many possible
$C$, so the estimates are uniform for fixed $d$.

After removing the obligatory $p-1$ copies of $p$, there are at most
$2d+2-2p$ entries in $\{2,\ldots,p\}$. Counting the multiplicities
gives $\binom{2d+1-p}{p-1}$ choices. Including the one-part core yields
$\sum_{j=0}^d\binom{2d-j}{j}=\Fib_{2d+1}$, by counting tilings
of a row of length $2d$ with singletons and dominoes.
\end{proof}
The Fibonacci number counts starting cores in the maximum. Evaluating
$h$ still requires following the finite map.

\subsubsection{A restriction on any periodic correction}
\begin{proposition}\label{pr:twopile}
Fix $d\ge3$. In the maximization defining $M_d(n)$, finitely many
families of starts, each available on every sufficiently large deck
and having eventually affine entry time, collectively dominate all
tall starts with exactly two nonsingletons. The comparison starts
may have a different number of nonsingletons.
\end{proposition}
\begin{proof}
Write $C$ for the first short core. Periodic $C$ gives time at most
$n-d$ and is covered by the all-ones lower bound in Section~\ref{sub:shorttime}.
For a nonperiodic $C$ one may remove any initial singletons, keeping
$C$ fixed. Extending a two-pile tall start of gap at least $d$ gives
time $n-s(C)-2+D_C(n)$ on every sufficiently large deck. Since the
number of targets is finite, one fixed representative per target
suffices.

Suppose the gap is $j<d$. The two large piles decrease together.
At maximum $d+2$ the core is $(d+2,a,2^M)$ with $a=d+2-j\ge3$.
For unbounded initial core mass and fixed gap, $M$ tends to infinity.
The next birth has size $M+2$ and descends alone to $2d+1$, with
followers $d+1,a-1$. Put $b=\min(a,d+1)$ and
$u=1+\ind_{\{a=d+2\}}$. The next tall move gives
$(2d,d,b-1,u+1)$ up to sorting. This is exactly the core reached
from the short state $P=(d+1,b,u+2)$ after its short move and the
descent to $2d$ on every sufficiently large deck.
Moreover the tall core $(d+2,b+1,2^u)$ gives $P$ in one move.
Pad this last core with singletons. The two paths meet at height
$2d$, so the next short core after $P$ is $C$. Reaching $C$ by
this alternative path takes $1+n-s(C)-3=n-s(C)-2$ steps, realizing the full two-pile
score on every large deck. Extra initial singletons in the original
start can only lower its score. Families of bounded initial core
mass themselves give fixed intercepts on every large deck.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Explicit entry times through \texorpdfstring{$d=13$}{d = 13}}\label{sub:exact}

Let $\mathcal R$ be the set of unpadded exit cores in \eqref{eq:exits}
without a mass restriction. For $C\in\mathcal R$ put
$V_C(n)=n-s(C)+D_C(n)$. By \eqref{eq:visit} and \eqref{eq:score},
$V_C(n)-e$ bounds the entry time for a start of cost $e$ with
designated core $C$, with equality for nonperiodic $C$.

\begin{table}[htbp]
\centering\small
\caption{Maximum entry times and starting cores $X$ that attain them
after padding with ones. The last column counts targets requiring a
search for ancestors.}
\label{tab:entry}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rllcrr@{}}
\toprule
$d$ & $M_d(n)$ & Range & Maximizing core $X$ & $|\mathcal R|$ & Exceptions\\
\midrule
3 & $3n-15$    & $n\ge13$ & $\varnothing$ &29&9\\
4 & $5n-48$    & $n\ge18$ & $\varnothing$ &99&1\\
5 & $6n-80$    & $n\ge23$ & $\varnothing$ &351&0\\
6 & $10n-193$  & $n\ge71$ & $(4)$ &1,275&0\\
7 & $8n-166$   & $n\ge93$ & $\varnothing$ &4,707&0\\
\midrule
8 & $7n-183$ & Eventual & $(6,5)$ & 17,577 & 26\\
9 & $8n-272$ & Eventual & $(18^2,17,15,13,2^2)$ & 66,197 & 84\\
10 & $11n-469$ & Eventual & $(20,19,12^2,6)$ & 250,953 & 110\\
11 & $15n-677$ & Eventual & $(22^2,21,17,16,15)$ & 956,385 & 629\\
12 & $16n-773$ & Eventual & $(17,11,7,5)$ & 3,660,541 & 49\\
13 & $20n-1{,}057$ & Eventual & $(4)$ & 14,061,141 & 1,447\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proposition}[Computer-assisted]\label{pr:entry}
For $3\le d\le7$ the formulas in Table~\ref{tab:entry} hold throughout
the indicated ranges. For $d=3,4,5$ the starting points are sharp.
For these three cutoffs and smaller positive deck sizes, $(1^n)$
attains the maximum except in the eight cases below, where padding
the indicated core with ones gives a maximizing start.
\[
\begin{array}{c|l}
 \text{Starting core}& (d,n)\\ \hline
 (2^2)&(4,6),(5,6)\\
 (3)&(4,9),(4,10),(5,10),(5,11)\\
 (3,2^2)&(5,9)\\
 (4)&(5,16)
\end{array}
\]
\end{proposition}

\begin{proof}[Verification]
Let $B$ be the greatest height on the tall paths from
$(2d)\cup\kappa(C)$ to the first short core over $C\in\mathcal R$.
For $d=3,4,5,6,7$ this gives $B=8,11,16,22,29$, respectively.
By \eqref{eq:exits}, $\max_{C\in\mathcal R}s(C)=d(d+2)$, so
$N=B+(d+1)^2$ exceeds $B+s(C)$ for every $C$.

For $n\ge N$ every short start has a tall image. The exit set
$\mathcal R$ is closed under returns and contains all periodic short
cores. Only the leader is shaved on the descent to $2d$, so this $B$
suffices in Lemma~\ref{lem:entry} and $V_C$ is affine for $n\ge N$.
Direct iteration at $N$ and $N+1$ therefore determines its slope
and intercept.

The five values of $N$ are $24,36,52,71,93$. For $n\ge N$ the
starts $X[n]$ in Table~\ref{tab:entry} attain the proposed lines.
Their first new pile has size $n$ or, at $d=6$, $n-3$. Both are at
least $2d$, so Lemma~\ref{lem:round} gives a fixed nonperiodic target
for each $d$. For the upper bound, compare the value at $N$ and the slope
with those of the proposed line. Only the all-ones start has cost zero,
so use $V_C$ at $C=(d+1)$ and $V_C-1$ elsewhere.

For each failed comparison trace all tall predecessors backwards.
At every visited core the two largest parts have gap less than $d$,
excluding a predecessor shaving just one pile. For each possible
new pile $m$ remove one copy and let $H$ be the largest remaining
part. If $H=d+1$, increment every remaining part and append twos to
reach $m$ parts when possible. If $H\ge d+2$, increment the $m$
largest remaining parts provided they are all at least $H-d$ and
all others are at most $H-d$. Ties give the same multiset.
These are precisely the inverses of the two kinds of tall moves.

All these searches terminate. Let $h_C$ be the largest $s$ among
$C$ and its tall ancestors. Each tall move reduces $s$ by one, so
allowing one initial short move gives the sharper bound
$V_C(n)-n+h_C+1$. It passes both comparisons for every exception.
For $d=3,4,5$ and $1\le n<N$, apply the distance recursion at the
end of the proof of Theorem~\ref{th:time} to all partitions. Comparing
the maximum with the stated starts verifies the formulas up to $N-1$
from their indicated onsets and the eight earlier exceptions. To read
off any earlier value, iterate the specified start to its first repeated
partition. Its first occurrence index, starting at zero, is $M_d(n)$.
In particular $M_3(12)=17$, $M_4(17)=39$ and $M_5(22)=62$,
which prove sharpness.
\end{proof}

\begin{proposition}[Computer-assisted]\label{pr:entrymore}
For $8\le d\le13$ the last six rows of Table~\ref{tab:entry} give
$M_d(n)$ and a maximizing start $X[n]$ for all sufficiently large $n$.
\end{proposition}
\begin{proof}[Verification]
Compare affine functions by slope and then by intercept. Test all
starts of cost zero or one first. These are the all-ones start,
a short start with one nonsingleton, or a single tall pile. The
last reaches the same target as the all-ones start at higher cost.
For all other starts compare $V_C-2$ with the proposed line for
each $C\in\mathcal R$. Compute $D_C$ by comparing follower lists
above height $2d+(d-1)(d+2)$ and matching the recurrent paths at or
below that height, as in Lemma~\ref{lem:entry}.

For every exceptional target, use the inverse moves of
Proposition~\ref{pr:entry}. Again all searches terminate and the gap
test excludes a predecessor shaving only one pile at every step.
The finite ancestor set excludes images of short starts for arbitrarily
large $n$. A tall start reaches $C$ in at most $h_C-s(C)$ moves,
giving $V_C-n+h_C$. Every resulting bound is at most the stated line.

For $d=8,13$ the short starts $X[n]$ in Table~\ref{tab:entry} attain
the proposed lines by \eqref{eq:score}. For $9\le d\le12$ the listed
tall cores have $s(X)=h_C>s(C)$ for their nonperiodic targets.
Their respective values of $h_C$ are $78,64,107,36$. Padding each
with ones attains the last bound. These comparisons concern finite
families of eventually affine functions and give no least onset.
\end{proof}

\Needspace{8\baselineskip}

\section{Open questions}\label{sec:questions}

\begin{enumerate}[label=\textbf{\arabic*.},itemsep=5pt]
\item \textbf{The linear term of the threshold.}
Does $\Delta_d=(n_1(d)-T_{d+1})/d$ converge? If it does not, what are
its limit points? By Theorem~\ref{th:link} this is equivalent to
the same question for $(\Em(d)-T_{d-1})/d$.
We have $1/2\le\limsup\Delta_d\le5/6$ and
$\limsup_{k\to\infty}\Delta_{2k+1}\ge2/5$.
Does the normalized excess tend to zero on any subsequence?

\item \textbf{Periods and numbers of cycles.}
Are the least periods of $F_d$ unbounded as $d$ varies? Is the number
of distinct periodic orbits unbounded? Proposition~\ref{pr:records}
and Theorem~\ref{th:bits} give lower bounds of $28{,}721$ and
$52{,}488$, respectively, on any uniform bounds. A rotation on
arbitrarily many independent binary coordinates would answer both
questions affirmatively. Does such a family exist?

\item \textbf{The unrestricted maximum excess.}
Is $\Em(d)=d^2/2$ for every even $d\ge2$?
A counterexample must have varying excess and a move with both
$L\ge d+3$ and $m\ge d+2$, by Theorem~\ref{th:constant} and
Proposition~\ref{pr:limited}. More generally, can $\Em(d)$ be
expressed directly in terms of $d$ without the cycle search of
Proposition~\ref{pr:weighted}?

\item \textbf{Growth of the Bulgarian cutoff.}
What is the sharp order of $D(n)$? Theorem~\ref{th:cut} gives a finite
calculation and a lower bound of order $\sqrt n$.
The upper bound from Theorem~\ref{th:log} is $(2+o(1))n/\log_2 n$.

\item \textbf{The correction to the maximum entry time.}
Is $b_d(n)$ constant for every fixed $d\ge1$?
If it can vary, what is the smallest such $d$ and what is the least
period of the correction? The formulas in Section~\ref{sec:computation}
show that any such $d$ must be at least $14$.
\end{enumerate}

\phantomsection

\end{document}